\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,etoolbox}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,hmargin=28mm,vmargin=26mm,headsep=7mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Lee periods and Vaisman rigidity on locally conformally K\"ahler manifolds},
  pdfauthor={Kefeng Liu, Liangdi Zhang},
  pdfsubject={Lee periods, the Ornea--Verbitsky conjecture and Vaisman rigidity},
  pdfkeywords={Locally conformally K\"ahler metric, Lee class, transverse form,
    pluriclosed metric, weight bundle, Vaisman metric},
  pdfdisplaydoctitle=true}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}{Corollary}[section]
\theoremstyle{remark}
\newtheorem{example}{Example}[section]
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\V}{\mathcal V}
\newcommand{\E}{\mathcal E}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}

\title[Lee periods and Vaisman rigidity]{Lee periods and Vaisman rigidity on\\
locally conformally K\"ahler manifolds}
\author{Kefeng Liu}
\address{Mathematical Sciences Research Center, Chongqing University of Technology,
Chongqing 400054, China}
\email{kefengliu@cqut.edu.cn}
\author{Liangdi Zhang}
\address{Mathematical Sciences Research Center, Chongqing University of Technology,
Chongqing 400054, China}
\email{ldzhang91@163.com}
\date{}
\makeatletter
\patchcmd{\@maketitle}{\global\topskip42\p@}{\global\topskip18\p@}{}{}
\patchcmd{\@setauthors}{\@topsep30\p@}{\@topsep22\p@}{}{}
\patchcmd{\@maketitle}{\dimen@34\p@}{\dimen@17\p@}{}{}
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}%
}{}
\makeatother
\subjclass[2020]{Primary 53C55. Secondary 32Q15, 53E30, 35K55}
\keywords{Locally conformally K\"ahler metric, Lee class, transverse form,
pluriclosed metric, weight bundle, Vaisman metric}

\begin{document}
\begin{abstract}
We use volume dissipation along a scalar flow to prove that a compact
complex manifold of dimension at least three admitting both a locally
conformally K\"ahler metric and a pluriclosed metric is K\"ahler.
Together with the two known cases involving balanced metrics, this
settles the Ornea--Verbitsky conjecture in these dimensions.
We prove a vanishing theorem for Lee periods that allows the
test forms to degenerate everywhere. We also obtain sharp estimates
for the Lee class and the degree of the weight bundle. Except at
one endpoint, equality characterizes strict LCK conformal classes
containing a Vaisman metric. For scalar errors at equal volumes
we determine the optimal constant for $(p,p)$-forms in complex
dimension at least $2(p+1)$.
\end{abstract}
\maketitle
\setlength{\parskip}{1pt plus .7pt minus .3pt}

\section{Introduction}

Can a compact non-K\"ahler manifold of complex dimension at least
three carry both a locally conformally K\"ahler (LCK) metric and a
pluriclosed (SKT) metric? Alexandrov and Ivanov~\cite[Remark~1]{AI}
showed that a single metric with both properties is K\"ahler.
We answer the question in the negative for two arbitrary metrics.

Fino and Vezzoni~\cite[Problem~3]{FV} asked the analogous question
for balanced and SKT metrics. Ornea and
Verbitsky~\cite[Questions~47.88--47.90]{OVbook} considered the two
pairs involving LCK metrics and conjectured that any two of the
three structures force the manifold to be K\"ahler
\cite[Conjecture~1.9]{OV}. Example~\ref{hopf} explains the dimension
restriction.

Throughout, $X$ is a compact connected complex manifold of dimension
$n\ge2$. We write $\theta$ for the Lee form of an LCK metric $\omega$
and $[\theta]$ for its de Rham class. We call $\omega$ strict if
$[\theta]\ne0$. Section~\ref{flow-section} fixes the geometric conventions.

Chen and Zheng~\cite[Theorem~1]{CZvolume} settled the balanced--SKT
case. For the LCK--balanced pair, early results concerned
nilmanifolds with invariant complex structure~\cite{OOS} and
completely solvable almost abelian solvmanifolds~\cite{Par}.
Pan, Sheng, and You~\cite[Corollary~3.6]{PSY} and Gentili and
Otiman~\cite[Theorem~1.1]{GO} obtained a nonzero positive
$d$-exact $(1,1)$-current on every compact strict LCK manifold.
Pairing the current with $\eta^{n-1}$ excludes a balanced metric
$\eta$ by Stokes' theorem.

For an SKT metric $\eta$, the form $\eta^{n-1}$ need not be closed.
In dimension at least three, Gentili and Otiman~\cite[Theorems~7.3--7.6]{GO}
excluded SKT metrics on certain compact quotients of Lie groups
and on compact manifolds bimeromorphic to Kato manifolds or to
LCK manifolds with potential.

Fino, Grantcharov, and Verbitsky~\cite[Conjecture~5.3]{FGV}
asked more generally whether a strict LCK manifold can carry a
Hermitian metric $\eta$ with $\partial\bar\partial(\eta^p)=0$ for some
$1\le p\le n-3$ if $n>3$, or $p=1$ if $n=3$. On compact strict
Vaisman manifolds, Angella and Otiman~\cite[Theorem~3.1(i)]{AO}
excluded such metrics for all $1\le p\le n-2$. For $p=n-2$, see
also Chiose and R\u{a}sdeaconu~\cite{CR}.

Where must the Lee form be exact if the test form degenerates?
Consider smooth real $(p,p)$-forms satisfying the weak positivity conditions
\begin{equation}\label{test}
 1\le p\le n-2,\qquad \Phi\ge0,\qquad \sqrt{-1}\partial\bar\partial\Phi\ge0 .
\end{equation}
A complex $p$-plane is null if $\Phi_x$ vanishes on it.
Let $k_\Phi(x)$ be the dimension of the span of all null $p$-planes
at $x$, or zero if there are none.

Let $\mathcal U$ consist of the points $x$ where some $\Phi$
satisfying~\eqref{test} has
\begin{equation}\label{null-criterion}
 k_\Phi(x)=0\qquad\text{or}\qquad p\bigl(n-1-k_\Phi(x)\bigr)>n-1 .
\end{equation}

\begin{theorem}\label{main}
On a compact LCK manifold of dimension $n\ge3$, the Lee form
is exact on an open neighborhood of $\mathcal U$.
\end{theorem}

The transverse locus of every test form lies in $\mathcal U$.
The second condition in~\eqref{null-criterion} allows null planes
at every point, with no continuity assumption on their span. For instance, when $n\ge6$ a single $(2,2)$-form
satisfying~\eqref{test} with at most one null two-plane at each
point forces $[\theta]=0$. Theorem~\ref{convex-periods} gives a
more general criterion combining forms of different degrees.

Every loop with nonzero Lee period meets $X\setminus\mathcal U$.
If $\omega$ is strict, this complement has positive
$(2n-1)$-dimensional Hausdorff measure by~\eqref{size}.

For a Hermitian metric $\eta$, the power $\eta^p$ is transverse
everywhere. If it satisfies~\eqref{test}, Theorem~\ref{main} gives
$\theta=df$ on $X$, so $e^{-f}\omega$ is K\"ahler.

\begin{corollary}\label{powers}
If a compact complex manifold of dimension $n\ge3$ admits a Hermitian
metric $\eta$ with $\partial\bar\partial(\eta^p)=0$ for some $1\le p\le n-2$,
then every LCK metric on it is globally conformally K\"ahler.
\end{corollary}

Corollary~\ref{powers} settles the case of conditions (i) and
(iii) in~\cite[Conjecture~5.3]{FGV} and includes $p=n-2$.
At this endpoint the balanced analogue fails. Fino, Grantcharov,
and Vezzoni~\cite{FGVe} constructed compact non-K\"ahler manifolds
with both balanced and astheno-K\"ahler metrics in dimensions four
and eleven. Latorre and Ugarte~\cite{LU} gave examples in every
dimension $n\ge4$.

Taking $p=1$ in Corollary~\ref{powers} settles the LCK--SKT case.
Together with the two balanced cases~\cite{CZvolume,GO,PSY}, this
proves the Ornea--Verbitsky conjecture~\cite[Conjecture~1.9]{OV}
in complex dimension at least three.

\begin{corollary}\label{ov}
A compact complex manifold of dimension at least three admitting
metrics in any two of the classes LCK, balanced, and SKT is K\"ahler.
\end{corollary}

For $1\le p\le n-2$, Theorem~\ref{main} forces
$\sqrt{-1}\partial\bar\partial\Psi$ to be negative on some $(p+1)$-plane
whenever $\Psi$ is transverse and $\omega$ is strict. How large
must this negative part be?

At $p=n-1$ a Gauduchon metric always supplies a transverse
$\partial\bar\partial$-closed form~\cite{Gau}. In this degree
Ornea and Verbitsky~\cite[Conjecture~4.14 and Theorem~4.17]{OV}
conjectured positivity of the weight bundle degree for every
Gauduchon metric on a strict LCK manifold and proved it for several
bimeromorphic classes in dimension greater than three.
Pan, Sheng, and You~\cite[Theorem~1.1]{PSY} and Gentili and
Otiman~\cite[Theorem~1.1]{GO} proved positivity in full generality.
We bound the degree $\deg_\Psi(L_\theta)$ of the weight bundle
from below, using the normalization in~\eqref{deg-def}.

For a Hermitian metric $\chi$ denote the $L^1$ norm of the Lee class by
\begin{equation}\label{lee-norm}
 N=N_\chi([\theta])=\inf_{f\in C^\infty(X,\mathbb R)}
              \int_X|(\theta+df)^{1,0}|_\chi\,\chi^n .
\end{equation}
We use unscaled wedge powers and write $V_\eta=\int_X\eta^n$,
which is $n!$ times the Riemannian volume of a Hermitian metric $\eta$.
For a real $(p,p)$-form $\Psi\ge\chi^p$, $1\le p\le n-1$, there is
a unique metric $W_*$ conformal to $\omega$ with
$\Psi\wedge W_*^{n-p}=W_*^n$. Explicitly,
\begin{equation}\label{mass}
 W_*=\left(\frac{\Psi\wedge\omega^{n-p}}{\omega^n}\right)^{1/p}\omega,
 \qquad V_*=V_{W_*},\qquad \rho=\frac{V_\chi}{V_*}.
\end{equation}
We have $0<\rho\le1$. Equality $\rho=1$ holds precisely when
$\Psi=\chi^p$ and $\chi$ is conformal to $\omega$
(see~\eqref{volume-equality}). Let $\Lambda\ge V_*$ be the unique
solution of
\begin{equation}\label{scale}
             nV_*^{p/n}\Lambda^{1-p/n}=(n-p)\Lambda+pV_\chi .
\end{equation}

\begin{theorem}\label{quant}
On a compact LCK manifold $(X,\omega)$, let $\chi$ be Hermitian
and $\Psi\ge\chi^p$ a smooth real $(p,p)$-form, $1\le p\le n-1$.
\begin{itemize}
\item[\textup{(i)}] If $p\le n-2$ and $\sqrt{-1}\partial\bar\partial\Psi\ge-\lambda\xi^{p+1}$
for some $\lambda\ge0$ and some $(1,1)$-form $0\le\xi\le\chi$
with $\xi^n=0$, then
\begin{equation}\label{direction}
                         pN^2\le\lambda\Lambda^2 .
\end{equation}
\item[\textup{(ii)}] If $p=n-1$ and $\partial\bar\partial\Psi=0$, then
\begin{equation}\label{degree}
                  \frac{2(n-1)}n N^2\le\deg_{\Psi}(L_\theta)\Lambda .
\end{equation}
\end{itemize}
\end{theorem}

For strict $\omega$ both estimates are nontrivial since $N>0$
by~\eqref{dual}. The Hopf metrics of Example~\ref{hopf} attain
both bounds at every volume ratio.

Can we take $\xi=\chi$ in~\eqref{direction}? This amounts to
allowing a scalar error
$\sqrt{-1}\partial\bar\partial\Psi\ge-\varepsilon\chi^{p+1}$.
At equal volumes, $\Psi=\chi^p$ and $\Lambda=V_\chi$.
If $2(p+1)\le n$, Theorem~\ref{scalar} gives the sharp bound
$pN^2\le\varepsilon V_\chi^2$. For $2(p+1)>n$ we obtain a lower
bound for Gauduchon metrics. Even in this class the coefficient
$p$ fails for $p=n-2$ (Example~\ref{ot}).

For fixed $\Psi$, both $W_*$ and $[\theta]$ are conformally
invariant. Which strict LCK conformal classes realize equality
in Theorem~\ref{quant}?

\begin{theorem}\label{rigid}
Let $\omega$ be a strict LCK metric on a compact $n$-fold.
Fix $1\le p\le n-1$ and $0<\rho\le1$, excluding $(p,\rho)=(n-1,1)$.
Equality in Theorem~\ref{quant} is attainable at volume ratio $\rho$ if and
only if $\omega$ is conformal to a Vaisman metric.
\end{theorem}

At $p=n-1$ and $\rho=1$, equality detects constant Lee length
in the Gauduchon metric. Example~\ref{ot} shows in every dimension
that this need not imply parallelism.

Sections~\ref{periods}, \ref{estimates} and~\ref{rigidity} prove
Theorems~\ref{main}, \ref{quant} and~\ref{rigid}, respectively.

\section{Preliminaries}\label{flow-section}

\subsection*{Hermitian metrics and Lee forms}
Let $J$ be the complex structure of $X$. We identify a Hermitian
metric $g$ with its fundamental form $\eta=g(J\,\cdot,\cdot)$.
All forms are smooth unless stated otherwise. We omit the wedge
sign between forms when there is no ambiguity. On real one-forms
we use $J\alpha=-\alpha\circ J=\sqrt{-1}(\alpha^{0,1}-\alpha^{1,0})$.

The metric $\eta$ is K\"ahler if $d\eta=0$. For a general Hermitian
metric we normalize its Lee form $\theta_\eta$ by
\begin{equation}\label{lee-general}
 d(\eta^{n-1})=(n-1)\theta_\eta\wedge\eta^{n-1}.
\end{equation}
Wedging with $\eta^{n-1}$ is an isomorphism from one-forms to
$(2n-1)$-forms, so $\theta_\eta$ is unique. A Hermitian metric
$\omega$ is \emph{locally conformally K\"ahler} if there is a real
one-form $\theta$ such that
\begin{equation}\label{lck}
 d\omega=\theta\wedge\omega,\qquad d\theta=0 .
\end{equation}
Then $\theta=\theta_\omega$ by~\eqref{lee-general}. Wherever $\theta=df$,
$e^{-f}\omega$ is K\"ahler. Conversely, if $e^{-f}\omega$ is K\"ahler
on a chart, then $df=\theta_\omega$ there.

A conformal change $\omega\mapsto e^u\omega$ replaces $\theta$ by
$\theta+du$. The periods $\int_\gamma\theta$ over closed curves
therefore depend only on the conformal class. They all vanish
exactly when $\omega$ is globally conformally K\"ahler. By
Vaisman's theorem~\cite[Theorem~2.1]{Vaisman}, a compact manifold
carrying a strict LCK metric admits no K\"ahler metric.
An LCK metric is \emph{Vaisman} if its Lee form is parallel for the
Levi-Civita connection.

For an LCK metric $\omega_0$ with Lee form $\alpha$ put
\begin{equation}\label{lee-square}
 c_\alpha=|\alpha^{1,0}|_{\omega_0}^2,\qquad
 \sigma=\sqrt{-1}\,\alpha^{1,0}\wedge\alpha^{0,1}
        =\tfrac12\alpha\wedge J\alpha .
\end{equation}
Where $\alpha\ne0$, the orthogonal splitting along the complex
Lee line and its complement is
\begin{equation}\label{split}
 \omega_0=\beta+\tau,\qquad \beta=\sigma/c_\alpha,\qquad
 \ker\beta=\ker\alpha^{1,0},\qquad \operatorname{rank}\tau=n-1 .
\end{equation}

\subsection*{Conditions on Hermitian powers}
For a Hermitian metric $\eta$ we follow~\cite[Section~2]{AO}.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}ll@{}}
\emph{Metric} & \emph{Condition on its fundamental form}\\[2pt]
Balanced & $d(\eta^{n-1})=0$, equivalently $\theta_\eta=0$\\
Pluriclosed (SKT) & $\partial\bar\partial\eta=0$\\
Astheno-K\"ahler & $\partial\bar\partial(\eta^{n-2})=0$ \quad$(n\ge3)$\\
Gauduchon & $\partial\bar\partial(\eta^{n-1})=0$
\end{tabular}
\end{center}
The SKT condition agrees with the astheno-K\"ahler condition in
dimension three and the Gauduchon condition in dimension two.
Every Hermitian conformal class contains a Gauduchon metric, unique
up to constant rescaling~\cite{Gau}.

By~\eqref{lee-general} and the Hodge star, $\eta$ is Gauduchon exactly when $\theta_\eta$ is co-closed.
\begin{equation}\label{gauduchon}
 2\sqrt{-1}\partial\bar\partial(\eta^{n-1})
 =(n-1)d(J\theta_\eta\wedge\eta^{n-1}),\qquad
 *_\eta\alpha=\frac{J\alpha\wedge\eta^{n-1}}{(n-1)!}.
\end{equation}
The first identity follows by applying $d$ to
$\sqrt{-1}(\bar\partial-\partial)\eta^{n-1}$.

\subsection*{The weight bundle}
Following~\cite[Section~2]{PSY}, let $L_\theta$ be the smooth trivial
complex line bundle with flat connection $d-\theta$ and holomorphic
structure $\bar\partial_\theta$. Its two connection components are
\begin{equation}\label{twist}
 \partial_\theta=\partial-\theta^{1,0}\wedge,\qquad
 \bar\partial_\theta=\bar\partial-\theta^{0,1}\wedge .
\end{equation}
Give the smooth trivializing section unit length. Where $\theta=df$,
the local holomorphic frame $e^f$ has squared norm $e^{2f}$. Thus
the real Chern curvature is
\begin{equation}\label{curvature}
 \Theta_\theta=-2\sqrt{-1}\partial\bar\partial f
              =-2\sqrt{-1}\partial\theta^{0,1}=-d(J\theta).
\end{equation}
For a real $\partial\bar\partial$-closed $(n-1,n-1)$-form $\Psi$ set
\begin{equation}\label{deg-def}
 \deg_{\Psi}(L_\theta)=\int_X\Theta_\theta\wedge\Psi .
\end{equation}
For $\Psi=\chi^{n-1}$ this is the Gauduchon degree with the factor
$1/(2\pi)$ omitted. Replacing $\theta$ by $\theta+du$ changes
$\Theta_\theta$ by $-2\sqrt{-1}\partial\bar\partial u$. For fixed $\Psi$ the
degree therefore depends only on $[\theta]$. If $d\Psi=0$, it
vanishes by~\eqref{curvature} and Stokes' theorem.

For a compact LCK metric $\omega_0$ with nowhere vanishing Lee form
$\alpha$, we will use the criterion
\begin{equation}\label{vaisman-test}
 \omega_0\text{ is Vaisman}\quad\Longleftrightarrow\quad
 \tfrac12\Theta_\alpha=c_\alpha\tau .
\end{equation}
Let $\nabla$ be the Levi-Civita connection of $\omega_0$.
The local conformal change to a K\"ahler metric gives
\[
 (d(J\alpha)-\alpha\wedge J\alpha+2c_\alpha \omega_0)(Y,Z)
              =-(\nabla_Y\alpha)(JZ)+(\nabla_Z\alpha)(JY).
\]
By~\eqref{lee-square} and~\eqref{curvature}, the curvature identity
in~\eqref{vaisman-test} is equivalent to the pluricanonical condition
$(\nabla_Y\alpha)(Z)+(\nabla_{JY}\alpha)(JZ)=0$. By A.~Moroianu and
S.~Moroianu~\cite{MM}, a compact pluricanonical LCK metric is
Vaisman. The converse follows by setting $\nabla\alpha=0$.

\subsection*{The norm of the Lee class}
If $[\theta]\ne0$, choose a closed $(2n-1)$-form $\zeta$ with
$\int_X\theta\wedge\zeta=1$. Every representative $\alpha$ satisfies
\begin{equation}\label{dual}
 1=\left|\int_X\alpha\wedge\zeta\right|
   \le C_{\chi,\zeta}\int_X|\alpha^{1,0}|_\chi\,\chi^n .
\end{equation}
Thus $N>0$ in~\eqref{lee-norm}. If $[\alpha]=[\theta]$ and $|\alpha^{1,0}|_\chi$
is a positive constant, then
\begin{equation}\label{norm-min}
 \int_X|\alpha^{1,0}|_\chi\,\chi^n=N
 \quad\Longleftrightarrow\quad d(J\alpha\wedge\chi^{n-1})=0 .
\end{equation}
By~\eqref{gauduchon}, the first variation along $du$ is a positive
multiple of $\int_Xdu\wedge J\alpha\wedge\chi^{n-1}$. Integration by
parts and convexity give~\eqref{norm-min}.

\subsection*{Positivity and the volume ratio}
A real $(p,p)$-form $\Phi$ is \emph{weakly positive} ($\Phi\ge0$)
if it restricts nonnegatively to every complex $p$-plane. It is
\emph{transverse} at a point if all these restrictions are
positive there~\cite{Al,AA}.
A weakly positive form of zero trace vanishes. In every unitary
frame its evaluations on coordinate $p$-planes are nonnegative
and sum to zero. Polarization in each vector gives the claim.

For the data in~\eqref{mass}, weak positivity and Maclaurin's
inequality for the eigenvalues of $\chi$ relative to $\omega$ give
\begin{equation}\label{volume-comparison}
 \left(\frac{W_*^n}{\omega^n}\right)^{p/n}
 =\frac{\Psi\wedge\omega^{n-p}}{\omega^n}
 \ge\frac{\chi^p\wedge\omega^{n-p}}{\omega^n}
 \ge\left(\frac{\chi^n}{\omega^n}\right)^{p/n}.
\end{equation}
Thus $W_*^n\ge\chi^n$. If the volumes agree, both inequalities
in~\eqref{volume-comparison} are equalities everywhere. The first
gives $\Psi=\chi^p$ by the zero trace criterion. The second forces
all eigenvalues to coincide since $p<n$. Conversely, these two
conditions give $W_*=\chi$. Hence
\begin{equation}\label{volume-equality}
 \rho=1\quad\Longleftrightarrow\quad V_\chi=V_*
 \quad\Longleftrightarrow\quad
 \Psi=\chi^p\ \text{and}\ \chi=e^u\omega\ \text{for some real }u .
\end{equation}
Equal volumes give $\Lambda=V_\chi$ by~\eqref{scale} but need not give equality in Theorem~\ref{quant}.

\subsection*{A scalar flow with fixed Lee form}
To allow several forms to be positive on different open sets,
we use a single flow for all degrees. Let $\Phi_j\ge0$ have
bidegree $(j,j)$ for $1\le j\le n-1$. Some may vanish identically.
Fix a Gauduchon metric $\kappa$ and $0<\delta\le1$. Define the regularized
forms $B_j$ and their normalized traces with respect to $G>0$ by
\begin{equation}\label{coeff}
 B_j=\Phi_j+\delta^{n-j}\kappa^j,\qquad
 Q_j(G)=\frac{B_jG^{n-j}}{G^n}.
\end{equation}
Define $H=H(G,x)>0$ by
\begin{equation}\label{speed-eqn}
                        \sum_{j=1}^{n-1} H^j Q_j(G)=1 .
\end{equation}
All coefficients $Q_j$ are positive, so the positive root is unique
and smooth. Since $Q_j(cG)=c^{-j}Q_j(G)$, we have $H(cG,x)=cH(G,x)$
for $c>0$.

Consider the flow
\begin{equation}\label{flow}
 \Omega=\omega+\sqrt{-1}\partial_\theta\bar\partial_\theta u>0,\qquad
 \dot u=F=H(\Omega,x),\qquad u(0)=0 .
\end{equation}
Where $\theta=df$, \eqref{twist} gives
$\partial_\theta\bar\partial_\theta u
=e^f\partial\bar\partial(e^{-f}u)$.
With $\widehat\omega=e^{-f}\omega$, $G=e^{-f}\Omega$ and $\tilde u=e^{-f}u$,
homogeneity yields
\begin{equation}\label{local}
 G=\widehat\omega+\sqrt{-1}\partial\bar\partial\tilde u,\qquad
 \partial_t\tilde u=H(G,x).
\end{equation}
Thus $G$ is K\"ahler and $d\Omega=\theta\wedge\Omega$.

With $B_1$ alone the speed is
$n/\tr_G B_1$, the reciprocal of the normalized trace in the
$J$-flow~\cite[(1.1)]{SW}. For $B_j=\kappa^j$, the quantity
$\binom nj Q_j(G)$ is the $j$-th elementary symmetric function of
$G^{-1}\kappa$ used in the inverse $\sigma_j$ flows of Fang and
Lai~\cite[(1-6)]{FL}. Phong and T\^o~\cite[(1.12)]{PT} studied
linear combinations of Hessian quotients. In~\eqref{speed-eqn}
the factors $H^j$ give a homogeneous speed even when the transverse
forms $B_j$ are unrelated.

The term with $j=1$ controls the derivative of the speed.
For instance, take $n=4$, $B_2=\kappa^2$ and $G=\diag(t,1,1,1)$
in a $\kappa$-unitary frame. With $B_2$ alone, the speed
$Q_2^{-1/2}=(2t/(1+t))^{1/2}$ has unbounded derivative at zero.

\begin{lemma}\label{linear}
Write $H_G[K]=\tr(A_GK)$ for the derivative in a Hermitian direction
$K$. Then
\begin{equation}\label{lin-bound}
 0<A_G\le HG^{-1}\le n\delta^{1-n}\kappa^{-1},\qquad
 H\tr_G\kappa\le n\delta^{1-n}.
\end{equation}
\end{lemma}
\begin{proof}
In a $G$-unitary frame diagonalizing $K$, let $x_i$ be its entries
and $E_I$ the coordinate plane indexed by $I$. Expanding the
quotient in~\eqref{coeff} gives
\begin{equation}\label{diagonal}
 Q_j(G+sK)=\sum_{|I|=j} b_I\prod_{i\in I}(1+sx_i)^{-1},
 \qquad b_I=\frac{1}{\binom nj}\frac{B_j|_{E_I}}{G^j|_{E_I}}.
\end{equation}
For $1\le |I|\le n-1$ put $w_I=b_I H^{|I|}$ and
$\mu=\sum_I |I|w_I$. By~\eqref{speed-eqn}, $\sum_Iw_I=1$.
Differentiating at $s=0$ yields
\begin{equation}\label{first-H}
 \mu\,\frac{H_G[K]}{H}=\sum_I w_I\sum_{i\in I}x_i .
\end{equation}
For nonzero $K\ge0$, the right side of~\eqref{first-H} lies in
$(0,\tr_G K]$. Since $\mu\ge1$, we obtain $0<A_G\le HG^{-1}$.
Finally $1\ge HQ_1\ge H\delta^{n-1}\tr_G\kappa/n$,
which gives both remaining bounds in~\eqref{lin-bound}.
\end{proof}

In the rest of this section $C_\delta,\lambda_\delta>0$ may depend on the
fixed data and on $\delta$. All coordinate estimates are local on
relatively compact charts.

\begin{lemma}\label{hessian}
For fixed $x$, $H$ is concave in $G$. Along a real coordinate line
$x(s)$ let $G=G(s)$ and $H=H(G(s),x(s))$. At a point where
$\tr G'=0$ in the coordinate frame,
\begin{equation}\label{hessian-bound}
                  H''-H_G[G'']\le C_\delta\tr G .
\end{equation}
\end{lemma}
\begin{proof}
Replacing $G(s)$ by $G(0)+sG'(0)$ leaves the left side
of~\eqref{hessian-bound} unchanged. Use~\eqref{diagonal} in the
fixed frame at $s=0$ with $K=G'(0)$. Only $B_j(x(s))$ varies in
$b_I(s)$. Set
\[
 q=H'/H,\qquad \ell_I=(\log b_I)',\qquad
 L_I=\ell_I-\sum_{i\in I}(x_i-q).
\]
In the ratios defining $\ell_I$ and $\ell_I'$ we may rescale
each simple vector to unit length in the original coordinates.
Transversality gives $|\ell_I|+|\ell_I'|\le C_\delta$.

At $s=0$, $L_I$ is the logarithmic derivative of the $I$-summand
in~\eqref{speed-eqn}. Differentiating twice gives
\begin{align}
 \sum_I w_I L_I&=0,\label{first-log}\\
 \mu\frac{H''}{H}
 &=-\sum_I w_I\left(L_I^2+\ell_I'
              +\sum_{i\in I}(x_i-q)^2+2q\ell_I\right).
              \label{squares}
\end{align}
Here~\eqref{first-log} replaces
$\sum_Iw_I\sum_{i\in I}(x_i-q)$ by $\sum_Iw_I\ell_I$.
For fixed coefficients $\ell_I=\ell_I'=0$, proving concavity.

Put $S=\tr G$ in the coordinate frame. Since $\tr K=0$,
$\min_i x_i\le0\le\max_i x_i$ and $|q|\le R:=\max_i|x_i-q|$.
For every $i$, $G\le S\Id$ and $B_1\ge \lambda_\delta\Id$ give
$w_{\{i\}}\ge \lambda_\delta H/S$. Keeping a term attaining $R$ in
\eqref{squares} and using $H\le C_\delta S$ from~\eqref{lin-bound},
we obtain
\[
 H''\le C_\delta H(1+R)-\lambda_\delta H^2 R^2/S\le C_\delta S .
 \qedhere
\]
\end{proof}

\begin{proposition}\label{alltime}
For each $0<\delta\le1$, the flow~\eqref{flow} has a smooth solution
with $\Omega(t)>0$ for all $t\ge0$.
\end{proposition}
\begin{proof}
Lemma~\ref{linear} gives strict parabolicity. Let $[0,T)$ be the maximal interval.

\noindent\emph{Speed.}
Differentiating~\eqref{flow} at $\Omega$ gives
$\dot F=H_G[\sqrt{-1}\partial_\theta\bar\partial_\theta F]$.
At a spatial extremum of $F$,
\[
 \sqrt{-1}\partial_\theta\bar\partial_\theta F
 =\sqrt{-1}\partial\bar\partial F
  +\sqrt{-1} F(\theta^{1,0}\wedge\theta^{0,1}-\partial\theta^{0,1}).
\]
The maximum principle and~\eqref{lin-bound}, which bounds the
zeroth order coefficient, yield
\begin{equation}\label{bounds}
 e^{-C_\delta t}\min_X F(0)\le F(t)\le e^{C_\delta t}\max_X F(0),
 \qquad \Omega\ge\frac{\delta^{n-1}}n F\kappa .
\end{equation}

\noindent\emph{Trace.}
At a spatial maximum of $S=\tr_\omega\Omega=\tr_{\widehat\omega}G$, take
holomorphic normal coordinates for $\widehat\omega$. There $\nabla\tr G=0$.
Let $\mathcal L z=H_G[\sqrt{-1}\partial\bar\partial z]$ at $G$. Summing~\eqref{hessian-bound} over
real coordinate directions gives
\begin{equation}\label{trace}
 \dot S=\sum_k\partial_k\partial_{\bar k}H
 \le H_G\!\left[\sum_k\partial_k\partial_{\bar k}G\right]
       +C_\delta S\le \mathcal L S+C_\delta S .
\end{equation}
Indeed, $\partial_k\partial_{\bar k}G_{i\bar j}
=\partial_i\partial_{\bar j}G_{k\bar k}$ by K\"ahler symmetry.
The first derivatives of $\widehat\omega^{-1}$ vanish, and~\eqref{lin-bound}
controls the terms containing its second derivatives. A finite
cover makes the constants uniform. Hence $\max_X S(t)\le ne^{C_\delta t}$.

\noindent\emph{Continuation.}
If $T<\infty$, \eqref{bounds} and~\eqref{trace} give $c\widehat\omega\le G\le C\widehat\omega$.
Thus $\mathcal L$ is uniformly elliptic and $\tilde u,\partial_t\tilde u$ are bounded.
Since $(\partial_t-\mathcal L)\partial_t\tilde u=0$, the Krylov--Safonov
estimate~\cite{KS} bounds $\partial_t\tilde u$ in a parabolic H\"older norm
on smaller charts for $T/2\le t<T$.

Apply the interior estimate of Tosatti, Wang, Weinkove, and
Yang~\cite[Theorem~1.2 and Section~2]{TWWY} to~\eqref{local}
on each time slice. In real coordinates $(x,y)$, $z=x+\sqrt{-1}y$, represent
$(G_{i\bar j})$ by
$\left(\begin{smallmatrix}\Re G&\Im G\\ -\Im G&\Re G\end{smallmatrix}\right)$.
Then
\begin{equation}\label{projection}
 G=\widehat\omega+\tfrac12 P(\nabla_x^2\tilde u),\qquad P(K)=\tfrac12(K+J^tKJ),
\end{equation}
where $\nabla_x^2$ denotes the Euclidean Hessian. For $K\ge0$, $P$ preserves
positivity and trace, and $\|K\|/2\le\|P(K)\|\le\|K\|$ in operator norm.
On a compact convex interval $c'\Id\le K\le C'\Id$ containing the
matrices in~\eqref{projection}, $H(P(K),x)$ is smooth, concave and
uniformly elliptic by Lemmas~\ref{linear} and~\ref{hessian}.
We obtain a uniform spatial $C^{2,\gamma}$ bound for $\tilde u$ for some
$0<\gamma<1$. Interior interpolation then gives
\[
 \|\nabla_x^2\tilde u(t)-\nabla_x^2\tilde u(s)\|_\infty
 \le C\|\tilde u(t)-\tilde u(s)\|_\infty^{\gamma/(2+\gamma)}
 \le C|t-s|^{\gamma/(2+\gamma)} .
\]
For each real coordinate $x_r$, the coefficients and right side of
\[
 (\partial_t-\mathcal L)\partial_r \tilde u=H_G[\partial_r \widehat\omega]+H_{x_r}(G,x)
\]
are now parabolically H\"older. Here $H_{x_r}$ holds $G$ fixed.
Interior Schauder estimates and iteration bound all derivatives up
to $T$. Since $\Omega(T)>0$ by~\eqref{bounds}, the solution extends
past $T$, a contradiction.
\end{proof}

\section{Lee periods and degenerate test forms}\label{periods}

Pan, Sheng, and You~\cite[Theorem~3.1]{PSY} derived a conformal
volume identity for LCK metrics. Chen and
Zheng~\cite{CZvolume,CZcriterion} studied volume in the Aeppli
class of a pluriclosed metric. We keep the test forms fixed and
evolve the LCK metric. The dissipation controls the Lee form
wherever the positive evaluations of the test forms control a
determinant.

\subsection*{The volume identity}
Assume $\partial\bar\partial\Phi_{n-1}=0$. Sums over $j$ run from
$1$ to $n-1$ unless indicated otherwise. Along~\eqref{flow} put
\begin{equation}\label{normalization}
 W=F^{-1}\Omega,\qquad \alpha=\theta-d\log F .
\end{equation}
The Lee form of $W$ is $\alpha$, with $\sigma$ as in~\eqref{lee-square}.
By~\eqref{speed-eqn},
\begin{equation}\label{normal}
       \sum_j Q_j(W)=1,\qquad \sum_j B_jW^{n-j}=W^n.
\end{equation}
Fix $1\le p\le n-1$ and write $m=n-p$, $k=n/p$ from now on.
We normalize the coefficient of $Q_p(W)$ in $v$ to one.
\begin{align}
 \V&=\frac mp\int_X\left(\sum_j\frac n{n-j}B_jW^{n-j}-W^n\right)
       =\int_X v W^n,\label{volume}\\
 v&=\frac mp\sum_j\frac{j}{n-j}Q_j(W),\qquad
 \E=-\sum_j Q_j'(W)[\sigma],\qquad I=\int_X\E W^n .\label{energy}
\end{align}
In~\eqref{energy} we differentiate only in $W$. By~\eqref{diagonal}
and~\eqref{normal}, $\E\ge0$ and
\begin{equation}\label{comparison}
 Q_p(W)\le v,\qquad
 \frac{m}{p(n-1)}\le v\le\frac{m(n-1)}p .
\end{equation}

\begin{proposition}\label{variation}
Along~\eqref{flow},
\begin{equation}\label{dissipation}
 -\frac p{nm}\dot\V=I+
 \sum_{j=1}^{n-2}\frac1{n-j-1}\int_X(\sqrt{-1}\partial\bar\partial\Phi_j)W^{n-j-1}
 -\frac12\deg_{\Phi_{n-1}}(L_\theta)+R_\delta ,
\end{equation}
where $|R_\delta|\le C\delta(1+\V)$ with $C$ independent of time
and $\delta$.
\end{proposition}
\begin{proof}
Let $Z=F^{-1}\dot\Omega$. By~\eqref{normal}, the first integrand
in~\eqref{volume} is stationary under $W\mapsto sW$ at $s=1$.
Thus the multiple of $W$ in $\dot W=Z-(\partial_t\log F)W$
drops out and
\begin{equation}\label{first-var}
 \frac p{nm}\dot\V=\int_X Z\left(\sum_j B_jW^{n-j-1}-W^{n-1}\right).
\end{equation}
Locally $\varphi=f-\log F$ gives $W=e^\varphi G$ and
$\alpha=d\varphi$ by~\eqref{normalization}. Since $G$ is K\"ahler,
\begin{align}
 Z&=e^\varphi\sqrt{-1}\partial\bar\partial(e^{-\varphi})
      =\sigma-\sqrt{-1}\partial\bar\partial\varphi,\label{local-Z}\\
 \sqrt{-1}\partial\bar\partial(W^l)
   &=(l\sqrt{-1}\partial\bar\partial\varphi+l^2\sigma)W^l .\label{local-power}
\end{align}
Combining~\eqref{local-Z} and~\eqref{local-power} for $l>0$ gives
\begin{equation}\label{parts}
 ZW^l=(l+1)\sigma W^l-\frac{\sqrt{-1}}l\partial\bar\partial(W^l).
\end{equation}
Use~\eqref{parts} for the positive exponents in~\eqref{first-var}
and~\eqref{local-Z} for $l=0$. The terms containing $\sigma$
sum to $-I$ since
\[
 \E W^n=n\sigma W^{n-1}-\sum_j(n-j)B_j\sigma W^{n-j-1}.
\]
For $l=n-j-1>0$, integration by parts transfers
$\sqrt{-1}\partial\bar\partial$ from $W^l$ to $B_j$.
Since $\partial\bar\partial B_{n-1}=0$ and $[\alpha]=[\theta]$,
\eqref{curvature}--\eqref{deg-def} give
\[
 \int_X\sqrt{-1}\partial\bar\partial\varphi\wedge B_{n-1}
 =-\tfrac12\deg_{B_{n-1}}(L_\theta).
\]
Substituting~\eqref{coeff}, the last degree contributes an error
$-\delta\deg_{\kappa^{n-1}}(L_\theta)/2$. For $j<n-1$ we have
\[
 \pm\delta^{n-j}\sqrt{-1}\partial\bar\partial(\kappa^j)\le C\delta^{n-j}\kappa^{j+1}
                         \le C\delta B_{j+1}.
\]
Equations~\eqref{normal} and~\eqref{comparison} bound the remaining
error by $C\delta\V$.
\end{proof}

We will also use~\eqref{dissipation} without regularization.
The proof only requires~\eqref{normal} along the path and
$\dot\Omega=\sqrt{-1}\partial_\theta\bar\partial_\theta F$ at the time of
evaluation. If $B_j=\Phi_j$ for every $j$, then $R_\delta=0$.

\subsection*{Choice of time}
Write $\V_\delta$ for the volume in~\eqref{volume}. At $t=0$,
the identity $\sum_j Q_j(\omega)F(0)^j=1$ implies
\begin{equation}\label{root}
 \max_j Q_j(\omega)^{1/j}\le F(0)^{-1}\le\sum_j Q_j(\omega)^{1/j}.
\end{equation}
Each term is at most one. Replacing $F(0)$ by the reciprocal
of the sum on the right makes $\sum_j Q_j(\omega)F(0)^j\le1$.
Thus $\V_\delta(0)$ is uniformly bounded. If $\Phi_j=0$ for $j\ne p$
and $\Phi_p=\Psi$, both bounds in~\eqref{root} converge uniformly
to $(\Psi\omega^m/\omega^n)^{1/p}$. Formula~\eqref{mass} still
defines a semipositive $W_*$ when $\Psi$ degenerates. Thus
$W(0)\to W_*$ uniformly and~\eqref{volume} gives
\begin{equation}\label{initial}
                \lim_{\delta\downarrow0}\V_\delta(0)=V_* .
\end{equation}

By Proposition~\ref{alltime} and~\eqref{comparison},
$\V_\delta(t)+\delta t$ attains a minimum on $[0,\infty)$.
At a minimizing time $t_\delta$,
\begin{equation}\label{minimum}
 \V_\delta(t_\delta)\le\V_\delta(0),\qquad
 -\dot\V_\delta(t_\delta)\le\delta .
\end{equation}
At $t_\delta=0$ the second inequality follows from the right derivative.

Assume now that
\begin{equation}\label{signs}
 \sqrt{-1}\partial\bar\partial\Phi_j\ge0\quad(j<n-1),\qquad
 \partial\bar\partial\Phi_{n-1}=0,\qquad \deg_{\Phi_{n-1}}(L_\theta)\le0 .
\end{equation}
By~\eqref{dissipation} and~\eqref{minimum},
\begin{equation}\label{small}
 0\le I(t_\delta)-\tfrac12\deg_{\Phi_{n-1}}(L_\theta)\le C\delta .
\end{equation}
In particular $I(t_\delta)\to0$ and $\deg_{\Phi_{n-1}}(L_\theta)=0$.

\subsection*{A convex condition on complex planes}
Set $r=n-1$ for the rest of the paper.
Take $\boldsymbol\Phi=(\Phi_1,\ldots,\Phi_r)$ as in~\eqref{coeff}
and~\eqref{signs}. Fix the Gauduchon metric
$\kappa$. At $x$ take a $\kappa$-unitary basis $e_1,\ldots,e_r$ of a
complex hyperplane in $T_x^{1,0}X$. Write $[r]=\{1,\ldots,r\}$ and
$E_I=\operatorname{span}_{\mathbb C}\{e_i:i\in I\}$. For all proper
subsets $I\subsetneq[r]$, including $\varnothing$, choose planes
$F_I\subset T_x^{1,0}X$ with
\begin{equation}\label{incidence}
 E_I\subset F_I,\qquad \dim_{\mathbb C} F_I=|I|+1,\qquad
 F_I\subset F_J\quad\text{if } I\subset J\subsetneq[r].
\end{equation}
For instance, one may adjoin the same line outside the hyperplane
to each $E_I$. Record the positive evaluations in two lists
\[
 \mathcal I=\{I\subsetneq[r]:\Phi_{|I|+1}|_{F_I}>0\},\qquad
 \mathcal J=\{J\subseteq[r]: J\ne\varnothing,\ \Phi_{|J|}|_{E_J}>0\}.
\]
Let $U(\boldsymbol\Phi)$ consist of the points where every such
choice satisfies
\begin{equation}\label{convex}
 (2,\ldots,2)\in
 \operatorname{conv}\{\mathbf 1_I:I\in\mathcal I\}
 +\operatorname{cone}\{\mathbf 1_J:J\in\mathcal J\}.
\end{equation}
Here $\mathbf 1_I\in\mathbb R^r$ is the incidence vector of $I$.
The cone consists of nonnegative linear combinations, including
zero. The convex hull of the empty set is empty.

\begin{theorem}\label{convex-periods}
For weakly positive $\Phi_j$ satisfying~\eqref{signs},
$U(\boldsymbol\Phi)$ is open. For fixed $\kappa$, the Lee class
vanishes on $\bigcup_{\boldsymbol\Phi}U(\boldsymbol\Phi)$.
\end{theorem}
\begin{proof}
Fix a representation in~\eqref{convex} with convex coefficients
$a_I$ and conic coefficients $b_J$. Every evaluation used with a
positive coefficient stays positive nearby. The choices in
\eqref{incidence} form a compact family over compact sets, by the
closed incidence conditions. Thus the projection of the failure
set is closed. Over a compact $K\subset U(\boldsymbol\Phi)$,
finitely many representations suffice, with all evaluations used
bounded below by a uniform $c_K>0$ relative to the corresponding
powers of $\kappa$.

\noindent\emph{Local estimate.}
Along the flow we claim that on $K$,
\begin{equation}\label{local-density}
 |\alpha^{1,0}|_\kappa\,\kappa^n\le C_K\sqrt{\E}\,W^n ,
\end{equation}
uniformly in time and $\delta$. Where $\alpha\ne0$, take the
hyperplane $\ker\alpha^{1,0}$ and diagonalize $W$ on it in a
$\kappa$-unitary basis $e_i$, with entries $x_i^{-1}$. Let $e_0$
be a $\kappa$-unit normal. Choose $w$ orthogonal to the hyperplane
for $W$ with $w-e_0$ in the hyperplane. Put
\[
 F_I=E_I+\mathbb C w,\qquad h=|w|_W^2,\qquad
 x_I=\prod_{i\in I}x_i,\qquad P=x_{[r]} .
\]
The triangular change of basis gives $W^n/\kappa^n=h/P$.
In the $W$-unitary frame $w/\sqrt h,\sqrt{x_i}e_i$, each
$E_J$ with $b_J>0$ contributes at least $c_K x_J/\binom n{|J|}$
to~\eqref{normal}. Thus $x_J\le C_K$ for these $J$.

The only nonzero eigenvalue of $\sigma$ relative to $W$ is
$|\alpha^{1,0}|_\kappa^2/h$, in the $w$ direction. The
$\kappa$-Gram determinant of $w$ and the $e_i$ for $i\in I$
is at least one. Differentiating the $F_I$ term
in~\eqref{diagonal} therefore gives
\begin{equation}\label{plane-energy}
 \E\ge c'_K\,|\alpha^{1,0}|_\kappa^2 x_I/h^2
 \qquad(a_I>0).
\end{equation}
Since the coefficients come from a finite list, \eqref{convex} gives
\[
 P^2=\prod_I x_I^{a_I}\prod_J x_J^{b_J}
 \le C'_K\max_{a_I>0}x_I .
\]
Together with~\eqref{plane-energy} this proves~\eqref{local-density}.

\noindent\emph{Periods.}
Let $\zeta$ be a closed $(2n-1)$-form supported in $K$.
At $t_\delta$, use $[\alpha]=[\theta]$, \eqref{local-density} and
Cauchy--Schwarz to obtain
\begin{equation}\label{period-zero}
 \left|\int_X\theta\wedge\zeta\right|
 \le C_\zeta\int_X\sqrt{\E}\,W^n
 \le C'_\zeta\sqrt{I\V_\delta}\longrightarrow0
\end{equation}
by~\eqref{comparison}, \eqref{minimum} and~\eqref{small}.
Poincar\'e duality with compact supports gives
$[\theta]|_{U(\boldsymbol\Phi)}=0$.
A loop in the union is covered by finitely many such sets.
Adding their forms degree by degree preserves~\eqref{signs}
and only enlarges the two lists in~\eqref{convex}.
The loop lies in the open set for the sum, so its Lee period is zero.
\end{proof}

\subsection*{Flags and null planes}
For $y\in\mathbb R^r$ write $y_I=\sum_{i\in I}y_i$ and $S=y_{[r]}$.
By separation, \eqref{convex} is equivalent to $\mathcal I\ne\varnothing$
and
\begin{equation}\label{dual-planes}
 y_J\le0\quad(J\in\mathcal J)
 \quad\Longrightarrow\quad
 2S\le\max_{I\in\mathcal I}y_I .
\end{equation}
Indeed, the sum in~\eqref{convex} is closed, and its support
function is finite precisely under the inequalities on the left.

Suppose every complete flag $L_1\subset\cdots\subset L_r$,
$\dim_{\mathbb C}L_j=j$, has $\Phi_j|_{L_j}>0$ for some $j$.
Order the axes so that $y_1\ge\cdots\ge y_r$ and write
$I_j=\{1,\ldots,j\}$, $I_0=\varnothing$. The flag of the
$E_{I_j}$ gives $I_j\in\mathcal J$ for some $j\ge1$, hence
$S\le0$. The flag of the $F_{I_j}$ gives $I_j\in\mathcal I$
for some $0\le j<r$. Then $y_{I_j}\ge jS/r\ge2S$.
Thus the flag condition implies~\eqref{convex}. In particular
it suffices that one $\Phi_j$ be transverse.

\begin{proof}[Proof of Theorem~\ref{main}]
Take $\Phi_p=\Phi$ and the other forms zero. At transverse points
the flag condition applies. Otherwise let $E$ be the span of the
null $p$-planes at a point satisfying~\eqref{null-criterion}.
Call an axis exterior if $e_i\notin E$. Their number $g$ satisfies
$pg\ge p(r-k_\Phi(x))>r$, so $p\ge2$.
Every $p$-set meeting an exterior axis is in $\mathcal J$, and
every such $(p-1)$-set is in $\mathcal I$.

To check~\eqref{dual-planes}, order $y_i$ as above. If $I_{p-1}$
meets an exterior axis, then $y_{I_p}\le0$, hence $S\le0$ and
$y_{I_{p-1}}\ge(p-1)S/r\ge2S$.
Otherwise let $v$ be the mean of the first $p-1$ entries and
$z$ the largest entry on an exterior axis. Adjoining that axis
to $I_{p-1}$ and $I_{p-2}$, respectively, gives
\[
 z\le\min\{v,-(p-1)v\},\qquad
 \max_{I\in\mathcal I}y_I\ge(p-2)v+z .
\]
Since $S\le(r-g)v+gz$,
\[
 2S-\max_{I\in\mathcal I}y_I
 \le (2r-2g-p+2)v+(2g-1)z .
\]
For $v\le0$ this is at most $(2r-p+1)v\le0$.
For $v>0$ it is at most $(2r+1-2pg)v<0$. Thus~\eqref{convex} holds in both cases.
The union in Theorem~\ref{convex-periods} contains $\mathcal U$,
as required.
\end{proof}

\begin{example}[Degenerate forms on a flat torus]\label{complement}
Put $\beta_j=\sqrt{-1}\,dz_j\wedge d\bar z_j$ and
$\kappa=\sum_j\beta_j$. For $n\ge3$, the closed forms
$\Phi_1=\kappa-\beta_1$ and $\Phi_2=\beta_1\Phi_1$ are nowhere
transverse. Yet every flag satisfies the flag condition, since
$\Phi_2$ is positive on every two-plane containing $\ker\Phi_1$.

For $n\ge6$, take instead the single closed form
$\Phi=\kappa\wedge\sum_{j=3}^n\beta_j$. Its only null two-plane
is the span of the first two coordinate vectors. A flag through
this plane fails the flag condition at every point, whereas
\eqref{null-criterion} holds everywhere.
\end{example}

\subsection*{The common degeneracy set}
On a strict LCK manifold, Theorem~\ref{main} rules out a transverse
$\partial\bar\partial$-closed $(p,p)$-form for $1\le p\le n-2$. Equivalently, by
Alessandrini's duality theorem~\cite[Theorem~3.2(4)]{Al}, there is a
nonzero strongly positive $\partial\bar\partial$-exact current of bidimension $(p,p)$
for each such $p$.

Let $Z$ be the complement of the union in
Theorem~\ref{convex-periods}. Then $Z\subset X\setminus\mathcal U$.
For any Riemannian metric $g$ on $X$,
\begin{equation}\label{size}
 [\theta]\ne0\quad\Longrightarrow\quad
                    \mathcal H_g^{2n-1}(Z)\ge c(X,g)>0 .
\end{equation}
Indeed, fix finitely many embedded circles spanning $H_1(X,\mathbb R)$.
Their oriented normal bundles are trivial. Choose a closed tube
$S^1\times\overline B^{\,2n-1}$ around each circle. If $[\theta]\ne0$,
some core circle has nonzero period. Every parallel circle in its tube
has the same period and meets $Z$. The Lipschitz projection of $Z$
in this tube onto the ball is therefore surjective. Taking the minimum
of the resulting lower bounds over the fixed tubes proves~\eqref{size}.

Thus if $\mathcal H_g^{2n-1}(Z)=0$, then $\theta=db$ and
$\omega_K=e^{-b}\omega$ is K\"ahler. In this case every form
in~\eqref{test} satisfies $\partial\bar\partial\Phi=0$, since
$\int_X(\sqrt{-1}\partial\bar\partial\Phi)\omega_K^{n-p-1}=0$ by Stokes' theorem and $\sqrt{-1}\partial\bar\partial\Phi\ge0$.

For example, let $X$ admit a holomorphic map of generic rank $n$
to a manifold carrying a transverse $(p,p)$-form $\Phi$ with
$\sqrt{-1}\partial\bar\partial\Phi\ge0$ and $1\le p\le n-2$. The pullback of $\Phi$ is transverse off
the proper analytic critical set, so $\mathcal H_g^{2n-1}(Z)=0$
and $X$ is K\"ahler.

\section{Estimates at a fixed volume ratio}\label{estimates}

Take $\Phi_p=\Psi$ and all other $\Phi_j=0$ in~\eqref{coeff}.
To sharpen~\eqref{period-zero}, we keep track of the determinant
$\chi^n/W^n$ throughout the argument.

\subsection*{The volume parameter}
In~\eqref{scale} the left side minus the right side equals
$p(V_*-V_\chi)$ at $\Lambda=V_*$ and decreases strictly to
$-\infty$ for $\Lambda>V_*$. This proves uniqueness. To express
$\Lambda$ in terms of the volume ratio, set
\begin{equation}\label{ratio}
 s=\frac{V_\chi}{\Lambda},\qquad q_s=\frac{m+ps}{n},\qquad
 V_*=q_s^k\Lambda,\qquad \rho=\frac{s}{q_s^k}.
\end{equation}
The map $s\mapsto s/q_s^k$ increases strictly from zero to one on
$[0,1]$ (see~\eqref{param}). In particular $s=1$ exactly when $\rho=1$.

In part~\textup{(i)} of Theorem~\ref{quant} we can replace
$\xi^{p+1}$ by a measurable form $\Gamma$ in the pointwise convex hull
\begin{equation}\label{hull}
 \Gamma\in\operatorname{conv}\{\xi^{p+1}:0\le\xi\le\chi,\ \xi^n=0\}
 \quad\text{almost everywhere}.
\end{equation}

The estimates extend to $\chi\ge0$. At a singular point of $\chi$
set $|\zeta|_\chi\chi^n=0$ for any $(1,0)$-covector $\zeta$.
This is continuous since the squared density is proportional to
$\det\chi$ times the cofactor quadratic form on $\zeta$.
If $V_*=0$, then $\Psi=0$ by the zero trace criterion and
$V_\chi=N=\Lambda=0$. We assume $V_*>0$ below.

\subsection*{The determinant and the Lee form}
Let $r_1\le\cdots\le r_n$ be the eigenvalues of $\chi$ relative to
$W$. Write $\mathbf r=(r_1,\ldots,r_n)$ and omit $r_i$ in
$\mathbf r_{\widehat i}$. For the elementary symmetric polynomials
$e_j$, with $e_0=1$, put
\begin{equation}\label{sym-def}
 S_j=\frac{e_j(\mathbf r)}{\binom nj}=\frac{\chi^jW^{n-j}}{W^n},\quad
 S=S_p,\quad P=\prod_i r_i,\quad
 z_i=\frac{e_p(\mathbf r_{\widehat i})}{\binom np},\quad z=z_1=\max_i z_i .
\end{equation}
Maclaurin's inequalities and~\eqref{normal}--\eqref{comparison} give
\begin{equation}\label{order}
 P\le S^k\le S\le Q_p(W)\le\min(1,v),\qquad V_\chi\le\V .
\end{equation}
For the pointwise and integral estimates put
\begin{equation}\label{exponents}
 a=\frac mn,\quad \nu=\frac{m-1}p,\quad
 \gamma=k+\nu,\quad \ell=k-\nu=1+\frac1p,\quad
 c=\frac pn a^\gamma,\quad A=\int_X z^\gamma W^n .
\end{equation}

\begin{lemma}\label{density-lemma}
At every time we have
\begin{equation}\label{density}
 \sqrt c\,|\alpha^{1,0}|_\chi\,\chi^n
       \le (z^\gamma\E)^{1/2}W^n,\qquad cN^2\le AI .
\end{equation}
\end{lemma}
\begin{proof}
Where $\chi>0$ use a $\chi$-unitary coframe in which
$W=\diag(r_1^{-1},\ldots,r_n^{-1})$ and write $\alpha_i$ for the
components of $\alpha^{1,0}$. In a $W$-unitary frame diagonalizing
$\sigma$, \eqref{diagonal} shows that $-Q_j'(W)[\sigma]$ is
monotone in $B_j$. Retaining $j=p$ and replacing $B_p$ by
$\chi^p$, we obtain
\begin{equation}\label{symmetric}
 \E\ge -S_p'(W)[\sigma]
 =\frac1{\binom np}\sum_i|\alpha_i|^2r_i^2e_{p-1}(\mathbf r_{\widehat i}).
\end{equation}
Indeed, only the diagonal entries $-r_i^2|\alpha_i|^2$ of
$-W^{-1}\sigma W^{-1}$ contribute to the derivative of the principal
minors at a diagonal matrix.

Let $y_i=(z_i/a)^{1/p}$. Maclaurin's inequalities give
\begin{equation}\label{mac}
 \prod_{j\ne i}r_j\le y_i^{n-1},\qquad
 e_{p-1}(\mathbf r_{\widehat i})\ge\binom{n-1}{p-1}y_i^{p-1}.
\end{equation}
Consequently
\begin{equation}\label{cofactor}
 c\binom np\Bigl(\prod_{j\ne i}r_j\Bigr)^2
 \le z_i^\gamma e_{p-1}(\mathbf r_{\widehat i})
 \le z^\gamma e_{p-1}(\mathbf r_{\widehat i}).
\end{equation}
Combining~\eqref{symmetric} and~\eqref{cofactor} with
$P=\chi^n/W^n$ gives the pointwise estimate. The integral bound
follows from $[\alpha]=[\theta]$ and Cauchy--Schwarz.
\end{proof}

\subsection*{Controlling the volume and the error terms}
Parameterize the volume ratio as in~\eqref{ratio} by
\begin{equation}\label{param}
 \psi(x)=\frac{x}{q_x^k},\qquad R(x)=1+\frac{px}m=\frac{q_x}{a},
                    \qquad 0\le x\le1 .
\end{equation}
Since $\psi'(x)=a^{-k}(1-x)R^{-k-1}$, we can define functions on
$[0,1]$ by
\begin{equation}\label{functions}
 f(\psi(x))=R^{-\gamma},\qquad g(\psi(x))=R^{-\ell},\qquad
 h(\psi(x))=R^{-\ell}(1+d_p x).
\end{equation}
We use $h$ only for $m\ge2$, in which case we put
\begin{equation}\label{error-data}
 d_p=\frac{p+1}{m-1},\quad b=\frac{m-1}n a^{-\ell},\quad
 U=\int_X\chi^{p+1}W^{m-1},\quad U_\Gamma=\int_X\Gamma W^{m-1}.
\end{equation}

\begin{lemma}\label{pointwise}
There is a measurable $x\colon X\to[0,1]$ such that, with $\psi_*=\psi(x)$,
the following inequalities hold almost everywhere.
\begin{align}
 P/v&\le \psi_*,& z^\gamma/v&\le f(\psi_*),\label{pointdet}\\
 S_{p+1}/(bv)&\le h(\psi_*),&
 \frac{\Gamma W^{m-1}}{bvW^n}&\le g(\psi_*)\qquad(m\ge2).
 \label{pointerr}
\end{align}
\end{lemma}
\begin{proof}
Where $S>0$ set $t=z/S$. Since~\eqref{sym-def} gives $\sum_i z_i=mS$,
$a\le t\le1$. Choose $x=m(1-t)/(pt)$, so $t=1/R(x)$.
With $y=(z/a)^{1/p}$, separating the terms containing $r_1$ gives
\[
 S-z\ge\frac pn r_1y^{p-1},\qquad
 P\le r_1y^{n-1}\le\frac np(S-z)y^m=S^k \psi_* .
\]
Now~\eqref{order} gives~\eqref{pointdet} since
$z^\gamma=S^\gamma t^\gamma$.

If $m\ge2$, Maclaurin's inequalities on $\mathbf r_{\widehat 1}$ give
\[
 S_{p+1}\le\frac{m-1}n y^{p+1}+\frac{p+1}n r_1y^p
 \le\frac{m-1}n y^{p+1}(1+d_p x).
\]
For each $\xi$ in~\eqref{hull}, the ordered eigenvalues relative
to $W$ are bounded above by the corresponding $r_i$ and the
smallest is zero. Only the first term is needed for $\xi^{p+1}$. Averaging
and using $(m-1)y^{p+1}/n=bS^\ell t^\ell$ proves~\eqref{pointerr}.
Where $S=0$ all left sides vanish and we take $x=0$.
\end{proof}

\begin{lemma}\label{concavity}
The functions $f$ and $g$ are strictly decreasing and strictly
concave. If $m\ge2$, so is $f+\zeta h$ for each $0\le\zeta\le1$.
\end{lemma}
\begin{proof}
Set $Z=R^\nu$, $Y=((1-x)Z)^{-1}$ and $C_0=a^k/m$. Differentiation
with respect to $\psi$ gives, for $x<1$,
\[
 f'=-C_0(2n-p-1)Y,\qquad g'=-C_0(p+1)\frac{Z}{1-x},
 \qquad h'=C_0d_p Z\quad(m\ge2).
\]
Since
\[
 \frac{dZ}{dx}=\frac{(m-1)Z}{mR},\qquad
 \frac{dY}{dx}=\frac{1+(n-1)x}{mR(1-x)^2Z},
\]
$Y$ increases from one. Hence $dY/dx\ge Z/(mR)$, and $f',g'$
are negative and strictly decreasing. For $m\ge2$ we have
$(f+\zeta h)'(0)<0$ and
\[
 \frac{d}{dx}(f'+\zeta h')
 \le-\frac{C_0Z}{mR}\bigl(2n-p-1-\zeta(p+1)\bigr)<0 .
\]
Continuity gives the assertions on the closed interval.
\end{proof}

Let $\Lambda_\V$ be the solution of~\eqref{scale} with $\V$ in place
of $V_*$. We now integrate~\eqref{pointdet} and~\eqref{pointerr}.

\begin{lemma}\label{average}
With $A$ as in~\eqref{exponents}, we have $A\le\V f(V_\chi/\V)$. For $m\ge2$,
\begin{equation}\label{product}
 AU_\Gamma\le\frac{(m-1)c}p \Lambda_\V^2,\qquad
 AU\le\frac{(m-1)c}p\bigl(\Lambda_\V^2+d_p V_\chi\Lambda_\V\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Use the probability measure $vW^n/\V$. The mean of $\psi_*$ is at
least $V_\chi/\V$ by~\eqref{pointdet}. Evaluate $f,g,h$ at $V_\chi/\V$.
Jensen's inequality and Lemmas~\ref{pointwise} and~\ref{concavity}
give $A\le\V f$ and, for $m\ge2$,
\begin{equation}\label{averages}
 U_\Gamma\le b\V g,\qquad
 A+\zeta U/b\le\V(f+\zeta h)\quad(0\le\zeta\le1).
\end{equation}
Thus $AU_\Gamma\le b\V^2fg$. Taking $\zeta=f/h\le1$ gives
$2\sqrt{A\zeta U/b}\le2\V f$, hence $AU\le b\V^2fh$.
By~\eqref{ratio}, \eqref{functions} and~\eqref{error-data},
\[
 b\V^2fg=\frac{(m-1)c}p \Lambda_\V^2,\qquad
 \frac hg=1+d_p V_\chi/\Lambda_\V .
\]
Substitution proves both bounds in~\eqref{product}.
\end{proof}

\subsection*{The two sharp bounds}
At the time $t_\delta$ chosen in~\eqref{minimum},
\eqref{order} and~\eqref{initial} give $V_\chi\le\V\le V_*+o(1)$.
For fixed $V_\chi$, $\Lambda_\V$ increases continuously with $\V\ge V_\chi$
by~\eqref{ratio}. Hence
\begin{equation}\label{limsup}
 \limsup_{\delta\downarrow0}\Lambda_\V\le \Lambda,\qquad A=O(1).
\end{equation}
The bound on $A$ follows from Lemma~\ref{average} and $f\le1$.

\begin{proof}[Proof of Theorem~\ref{quant}]
Apply Proposition~\ref{variation} at $t_\delta$.

\noindent\emph{(i)}
Let $\Gamma=\xi^{p+1}$. Since $\sqrt{-1}\partial\bar\partial\Psi\ge-\lambda\Gamma$,
\eqref{minimum} gives $I\le\lambda U_\Gamma/(m-1)+O(\delta)$.
By~\eqref{density} and~\eqref{product},
\[
 cN^2\le AI\le\frac{\lambda}{m-1}AU_\Gamma+O(\delta)
        \le\frac{\lambda c}{p}\Lambda_\V^2+O(\delta).
\]
Letting $\delta\downarrow0$ and using~\eqref{limsup} gives $pN^2\le\lambda\Lambda^2$.

\noindent\emph{(ii)}
Now $m=1$ and $\partial\bar\partial\Psi=0$. Thus $0\le I\le\deg_{\Psi}(L_\theta)/2+O(\delta)$,
so $\deg_{\Psi}(L_\theta)\ge0$. Since $\gamma=k$,
Lemma~\ref{average} gives $A\le a^k\Lambda_\V$. Therefore
\[
 cN^2\le AI\le \tfrac12 a^k\Lambda_\V\deg_{\Psi}(L_\theta)+O(\delta).
\]
Use~\eqref{limsup} and $c=(n-1)a^k/n$ to conclude
$2(n-1)N^2/n\le\deg_{\Psi}(L_\theta)\Lambda$.
\end{proof}

\noindent\emph{Errors in all directions.}
For $p\le n-2$, suppose more generally that $\Gamma$ satisfies
\eqref{hull} and
\begin{equation}\label{defect}
 \sqrt{-1}\partial\bar\partial\Psi\ge-\varepsilon\chi^{p+1}-\lambda\Gamma
 \quad\text{almost everywhere},\qquad \varepsilon,\lambda\ge0 .
\end{equation}
At $t_\delta$, \eqref{dissipation} now gives
$(m-1)I\le\varepsilon U+\lambda U_\Gamma+O(\delta)$.
Multiplying by $A$, applying both estimates in~\eqref{product}
and passing to the limit as in part~\textup{(i)} gives
\begin{equation}\label{bound}
 pN^2\le(\varepsilon+\lambda)\Lambda^2+
               \frac{p+1}{m-1}\varepsilon V_\chi\Lambda .
\end{equation}

\subsection*{Sharpness}
\begin{example}[Hopf manifolds and line bundles]\label{hopf}
We use the line bundle construction of Vaisman~\cite[Theorem~3.5]{V82}
in the form described by Istrati~\cite[proof of Theorem~2.4]{Istrati}.
Let $E$ be a negative Hermitian holomorphic line bundle over a
compact complex $(n-1)$-fold. Divide the complement of its zero
section by $v\mapsto2v$. The quotient $X$ is compact with fiber
$\mathbb C^*/2^{\mathbb Z}$. The bundle
$\mathcal O_{\mathbb P^{n-1}}(-1)$ gives the standard Hopf manifold.
Put $\varphi=\log|v|_E^2$ on the cover. The metric and its Lee form
\begin{equation}\label{bundle}
 \omega=e^{-\varphi}\sqrt{-1}\partial\bar\partial(e^\varphi),
 \qquad \theta=-d\varphi
\end{equation}
descend to $X$. The Lee period along the dilation is $-\log4$.
Expanding~\eqref{bundle} gives a rank $n-1$ form
$\tau=\sqrt{-1}\partial\bar\partial\varphi$ and a rank one form
$\beta=\sqrt{-1}\partial\varphi\wedge\bar\partial\varphi$ positive on the
vertical line. Thus $|\theta^{1,0}|_\omega=1$ and
$\omega=\tau+\beta$ is the splitting~\eqref{split}.
For any flag starting with the vertical line, $\tau^j$ vanishes on
$L_j$ for all $j$, in contrast to the first pair of forms in
Example~\ref{complement}.

Take $\chi=\tau+s\beta$ and $\Psi=\chi^p$, $0<s\le1$.
The identities $\beta^2=\tau^n=0$ and
$\sqrt{-1}\partial\bar\partial\beta=-\tau^2$ give
\begin{align}
 \sqrt{-1}\partial\bar\partial\Psi&=-ps\,\tau^{p+1},&
 \deg_{\chi^{n-1}}(L_\theta)&=\frac{2(n-1)}n sV_\omega,\label{hopf-derivative}\\
 V_\chi&=sV_\omega,& V_*&=q_s^k V_\omega,\qquad \Lambda=V_\omega .\label{hopf-mass}
\end{align}
For $s=1$ the first formula in~\eqref{hopf-derivative} agrees with
the Vaisman power formula in~\cite[Proposition~3.10]{AGL}. For $n=2$, $\omega$ is pluriclosed, showing that
Corollary~\ref{ov} fails in dimension two.

Since $|\theta^{1,0}|_\chi=s^{-1/2}$ and
$d(J\theta\wedge\chi^{n-1})=-2\tau^n=0$, \eqref{norm-min} gives
$N=\sqrt{s}\,V_\omega$. Equations~\eqref{hopf-derivative}
and~\eqref{hopf-mass} yield equality in~\eqref{direction} with
$\xi=\tau$, $\lambda=ps$ for $p\le n-2$, and in~\eqref{degree}
for $p=n-1$. By~\eqref{ratio} this realizes every $\rho\in(0,1]$.
\end{example}

\noindent\emph{Constants independent of the volume ratio.}
Let $\omega$ be strict and $\chi>0$. Substituting~\eqref{ratio}
in~\eqref{bound} with $\lambda=0$ and in~\eqref{degree} gives
\begin{align}
 \frac{\varepsilon V_*^2}{N^2}
 &\ge p\,\frac{q_s^{2k}}{1+d_p s}
 >p\left(\frac{n-p}n\right)^{2n/p}
 &&(p\le n-2,\ \sqrt{-1}\partial\bar\partial\Psi\ge-\varepsilon\chi^{p+1}),\label{obstruction}\\
 \frac{\deg_{\Psi}(L_\theta)V_*}{N^2}
 &\ge\frac{2(n-1)}n q_s^k
 >\frac{2(n-1)}{n^{1+n/(n-1)}}
 &&(p=n-1,\ \partial\bar\partial\Psi=0).\label{deg-old}
\end{align}
Indeed, $s>0$ and $(1+ps/m)^{2k}\ge1+2ns/m>1+d_p s$
for $m\ge2$. The second strict inequality follows from $q_s>1/n$.
By continuity, approaching either constant requires $s\to0$, or
equivalently $\rho\to0$.

In Example~\ref{hopf} we may take $\varepsilon=ps$ since
$\tau\le\chi$. The quotients in~\eqref{obstruction} and~\eqref{deg-old}
are then $p q_s^{2k}$ and $2(n-1)q_s^k/n$, respectively.
Both tend to the stated constants as $s\downarrow0$.

\subsection*{The scalar error at equal volumes}
For $1\le p\le n-2$ and fixed $\rho$, let
\begin{equation}\label{best-constant}
 C_{n,p}(\rho)=\inf\frac{\varepsilon\Lambda^2}{pN^2},
 \qquad \sqrt{-1}\partial\bar\partial\Psi\ge-\varepsilon\chi^{p+1}.
\end{equation}
The infimum ranges over compact strict LCK $n$-folds, Hermitian
$\chi$, forms $\Psi\ge\chi^p$ with volume ratio $\rho$, and
admissible $\varepsilon\ge0$. By~\eqref{bound} with $\lambda=0$
and Example~\ref{hopf},
\begin{equation}\label{scalar-range}
 \frac{1}{1+d_p s}\le C_{n,p}(\rho)\le1 .
\end{equation}
At $\rho=1$ this bounds the infimum in~\eqref{best-constant}
from below by $(n-p-1)/n$.
By~\eqref{volume-equality}, the problem then concerns just one
strict LCK metric $\chi$, with $\Psi=\chi^p$ and $\Lambda=V_\chi$.
Let $\alpha$ be the Lee form of $\chi$. We use~\eqref{lee-square}
with $\omega_0=\chi$, so $N=N_\chi([\alpha])$ since $[\alpha]=[\theta]$.

Write $q=p+1$, $q'=n-q$ and $L=\varepsilon/p$ in this subsection.
For real $v$ put $\overline{v}=V_\chi^{-1}\int_X v\,\chi^n$.

\begin{lemma}\label{eigen-bound}
Let $h_1\ge\cdots\ge h_n$ have sum $\mu$ and
$\sum_{i=1}^q h_i\le qL$. Put $a=(\mu-qL)/q'$ and $b=qL-(q-1)a$.
Then
\begin{equation}\label{eigen-est}
 h_n\ge \mu-rL,\qquad h_1\le b,\qquad
 \sum_{i=1}^n h_i^2\le
 \begin{cases}
  (\mu-rL)^2+rL^2,&q\le q',\\
  b^2+ra^2,&q>q'.
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
The first $r$ entries have mean at most $L$, and the last $q'$
have mean at least $a$. Thus $h_n\ge \mu-rL$ and $h_2,\ldots,h_q\ge a$,
giving $h_1\le b$.

Let $\mathbf 1=(1,\ldots,1)$ and $v_j=\mathbf 1_{\{1,\ldots,j\}}-
(j/n)\mathbf 1$. For $h=(h_1,\ldots,h_n)$,
\[
 h-\frac{\mu}{n}\mathbf 1=\sum_{j=1}^r(h_j-h_{j+1})v_j,\qquad
 |v_j|^2=\frac{j(n-j)}n,\qquad
 \sum_{i=1}^q(v_j)_i=\frac{\min\{jq',q(n-j)\}}n .
\]
The ratio of $|v_j|$ to the last sum decreases up to $j=q$ and
increases thereafter. Its maximum is $\sqrt{nr}/\min\{q,q'\}$.
Since the coefficients are nonnegative,
\[
 \left|h-\frac{\mu}{n}\mathbf 1\right|
 \le\frac{\sqrt{nr}}{\min\{q,q'\}}\,q\left(L-\frac{\mu}{n}\right).
\]
Squaring and adding $\mu^2/n$ gives~\eqref{eigen-est}.
\end{proof}

\begin{theorem}\label{scalar}
Let $\chi$ be a strict LCK metric on a compact $n$-fold, with Lee
form $\alpha$. If $1\le p\le n-2$ and
$\sqrt{-1}\partial\bar\partial(\chi^p)\ge-pL\chi^{p+1}$, then
\begin{align}
 L&\ge\overline{c_\alpha}\ge\frac{N^2}{V_\chi^2}
 &&(q\le q'),\label{scalar-low}\\
 L&\ge\frac{q'}q\,\overline{c_\alpha}\ge
       \frac{q'}q\,\frac{N^2}{V_\chi^2}
 &&(q>q',\ \chi\ \text{Gauduchon}).\label{scalar-high}
\end{align}
In particular $C_{n,p}(1)=1$ if $2(p+1)\le n$.

For $q<q'$, equality throughout~\eqref{scalar-low} holds exactly
when $\chi$ is Vaisman and $L=c_\alpha$.
Equality throughout~\eqref{scalar-high} holds exactly when
$c_\alpha$ is a positive constant, $\Theta_\alpha=2r\sigma$
and $L=q'c_\alpha/q$.
\end{theorem}
\begin{proof}
Use $\chi$ for traces and norms. Set
\begin{equation}\label{scalar-tensor}
 H_p=\tfrac12\Theta_\alpha-p\sigma,\qquad \mu=\tr_\chi H_p,\qquad
 -\tfrac1p\sqrt{-1}\partial\bar\partial(\chi^p)=H_p\wedge\chi^p .
\end{equation}
The last identity follows from~\eqref{local-power} and~\eqref{curvature}. On a $q$-plane, $(H_p\wedge\chi^p)/\chi^q$ equals
the trace of the restriction of $H_p$ divided by $q$. Its maximum is the
mean of the largest $q$ eigenvalues of $H_p$, hence at most $L$.

\noindent\emph{Two integral identities.}
Stokes' theorem applied to $J\alpha\wedge\chi^r$ and
$J\alpha\wedge\frac12\Theta_\alpha\wedge\chi^{n-2}$ gives
\begin{equation}\label{curv-stokes}
 \int_X\tfrac12\Theta_\alpha\chi^r=r\int_X\sigma\chi^r,\qquad
 \int_X(\tfrac12\Theta_\alpha)^2\chi^{n-2}
 =(n-2)\int_X\sigma\,\tfrac12\Theta_\alpha\chi^{n-2}.
\end{equation}
Substitute $\tfrac12\Theta_\alpha=H_p+p\sigma$ and use $\sigma^2=0$.
The second identity becomes
$\int_X H_p^2\chi^{n-2}=(q'-q)\int_X\sigma H_p\chi^{n-2}$.
Using $nr\,H_p\sigma\chi^{n-2}/\chi^n
=c_\alpha\mu-\langle H_p,\sigma\rangle_\chi$ and the analogous
identity for $H_p^2$ gives
\begin{equation}\label{scalar-mean}
 \overline{\mu}=q'\overline{c_\alpha},\qquad
 \overline{\mathcal R}=0,\qquad
 \mathcal R=\mu^2-|H_p|^2+(q-q')\bigl(c_\alpha \mu-\langle H_p,\sigma\rangle_\chi\bigr).
\end{equation}
In particular $nL\ge\overline{\mu}>0$ by strictness. If $\chi$ is
Gauduchon, $d(J\alpha\wedge\chi^r)=0$ by~\eqref{gauduchon}, so
$\mu=q'c_\alpha$ pointwise.

\noindent\emph{Case $q\le q'$.}
Since $\sigma$ is semipositive with trace $c_\alpha$,
Lemma~\ref{eigen-bound} gives
$\langle H_p,\sigma\rangle_\chi\ge c_\alpha(\mu-rL)$. As $q-q'\le0$,
\[
 \mathcal R\ge \mu^2-(\mu-rL)^2-rL^2+(q-q')c_\alpha rL
   =rL\bigl(2\mu-nL+(q-q')c_\alpha\bigr).
\]
Averaging gives $0\ge nrL(\overline{c_\alpha}-L)$.

\noindent\emph{Case $q>q'$ with $\chi$ Gauduchon.}
With $a,b$ from Lemma~\ref{eigen-bound},
$\langle H_p,\sigma\rangle_\chi\le c_\alpha b$.
Since $\mu=b+ra$ and $a=c_\alpha-qL/q'$, \eqref{eigen-est} gives
\[
 \mathcal R\ge \mu^2-b^2-ra^2+(q-q')c_\alpha ra
   =ra\bigl(2qL+(q-q')(c_\alpha-a)\bigr)
   =\frac{nrqL}{q'}a .
\]
Thus $\overline{a}\le0$, or $\overline{c_\alpha}\le qL/q'$.
In both cases
\begin{equation}\label{scalar-cs}
 N/V_\chi\le\overline{\sqrt{c_\alpha}}\le\sqrt{\overline{c_\alpha}}
\end{equation}
by~\eqref{lee-norm} and Cauchy--Schwarz. This proves both estimates.
For $q\le q'$, \eqref{scalar-low} and~\eqref{scalar-range} give
$C_{n,p}(1)=1$.

\noindent\emph{Equality.}
Suppose equality holds throughout~\eqref{scalar-low} or~\eqref{scalar-high}.
By~\eqref{scalar-cs}, $c_\alpha$ is a positive constant and
$\alpha$ minimizes the norm. Thus $\chi$ is Gauduchon
by~\eqref{norm-min} and~\eqref{gauduchon}. The nonnegative
differences in the estimates for $\mathcal R$ have zero integral
and vanish pointwise.

If $q<q'$, then $L=c_\alpha$ and the Lee line realizes the least
eigenvalue $\mu-rL$. The other $r$ eigenvalues have mean $L$.
Their largest $q<r$ have mean at most $L$, so all $r$ equal $L$.
Hence $H_p=c_\alpha(\chi-q\beta)$, giving
$\tfrac12\Theta_\alpha=c_\alpha\tau$. This is the Vaisman
condition by~\eqref{vaisman-test}.

If $q>q'$, then $a=0$ and the Lee line realizes $h_1=b=qL$.
Since $h_2,\ldots,h_q\ge a$, the sum bound forces these entries
to vanish. The remaining entries are nonpositive with sum zero.
Thus $H_p=q'\sigma$ and $\tfrac12\Theta_\alpha=r\sigma$.

Conversely, in both cases $\alpha$ is co-closed with constant length.
Thus~\eqref{norm-min} gives $N^2=c_\alpha V_\chi^2$.
For $H_p=c_\alpha(\chi-q\beta)$ and $H_p=q'\sigma$, the largest
$q$ eigenvalues have mean $c_\alpha$ and $q'c_\alpha/q$, respectively.
These are the least admissible values of $L$ by~\eqref{scalar-tensor}.
\end{proof}

At $2(p+1)=n$ the optimal constant is still one, but the coefficient
of $\langle H_p,\sigma\rangle_\chi$ in~\eqref{scalar-mean} vanishes.
Thus equality in the middle degree remains unclassified here.
For $2(p+1)>n$, the Gauduchon hypothesis enters through the
pointwise trace identity. Example~\ref{ot} shows that
$C_{n,n-2}(1)<1$. We leave the optimal constants for
$2(p+1)>n$ and for $\rho<1$ open.

\section{Equality and Vaisman rigidity}\label{rigidity}

We return to equality in Theorem~\ref{quant}. The rank condition
on $\xi$ gives rigidity even at $2(p+1)=n$.
Throughout, $\omega$ is strict and $\chi>0$.
We use~\eqref{split} for the metric $\omega_0$ below.
\begin{lemma}\label{stationary}
Equality in~\eqref{bound} or~\eqref{degree} implies
\begin{equation}\label{model}
 \Psi=\chi^p,\qquad \chi=\tau+s\beta
\end{equation}
for some $\omega_0$ conformal to $\omega$ whose Lee form is
co-closed and has constant nonzero length. Moreover,
\begin{equation}\label{Nvolume}
             V_\chi=sV_{\omega_0},\qquad \Lambda=V_{\omega_0},\qquad N=\sqrt{c_\alpha s}\,V_{\omega_0} .
\end{equation}
In~\eqref{bound}, $\varepsilon=0$, $\lambda=ps\,c_\alpha$ and
$-\sqrt{-1}\partial\bar\partial(\chi^p)=ps\,c_\alpha \Gamma$ almost everywhere.
\end{lemma}

\begin{proof}
\emph{First variation.}
Keep $\theta$ and the test forms fixed. Since $N>0$, at equality
the upper bound for $N^2$ increases strictly with $\Lambda$ and
hence with $V_*$. Thus $\omega$ minimizes $V_*$ among LCK metrics
with Lee form $\theta$. Write $\omega=F_*W_*$ and vary $\omega$ by
\begin{equation}\label{variation-path}
 \Omega(t)=\omega+t\sqrt{-1}\partial_\theta\bar\partial_\theta F_* .
\end{equation}
For small $|t|$, \eqref{variation-path} preserves the Lee form.
With $B_p=\Psi$ alone, $v=1$ and $\V(t)$ is the volume of the
representative~\eqref{mass} for $\Omega(t)$. At $t=0$, we have
$W=W_*$ and $\dot\V=0$. The unregularized identity~\eqref{dissipation}
therefore gives
\begin{equation}\label{stationary-I}
 I=
 \begin{cases}
 \displaystyle-\frac1{m-1}\int_X(\sqrt{-1}\partial\bar\partial\Psi)W_*^{m-1},& p\le n-2,\\[5pt]
 \displaystyle\tfrac12\deg_{\Psi}(L_\theta),& p=n-1 .
 \end{cases}
\end{equation}

\noindent\emph{Equality in the integral estimates.}
At $W_*$ we have $\V=V_*$. With~\eqref{stationary-I},
Lemmas~\ref{density-lemma} and~\ref{average} give
\[
 cN^2\le AI\le
 \begin{cases}
  A(\varepsilon U+\lambda U_\Gamma)/(m-1),&p\le n-2,\\
  V_*f(\rho)\deg_{\Psi}(L_\theta)/2,&p=n-1 .
 \end{cases}
\]
By~\eqref{product} and the assumed equality, both inequalities
are equalities. Thus $cN^2=AI$. For
$p\le n-2$ the weakly positive error in~\eqref{defect} has zero
integrated trace against $W_*^{m-1}$, so
\[
 -\sqrt{-1}\partial\bar\partial\Psi
     =\varepsilon\chi^{p+1}+\lambda\Gamma\quad\text{almost everywhere}.
\]
If $\varepsilon>0$, the left side is closed and transverse everywhere.
When $p+1=n-1$ it also has degree zero by~\eqref{curvature}.
Taking this form as the sole nonzero test in
Theorem~\ref{convex-periods} would give $[\theta]=0$. Hence
$\varepsilon=0$ and $\lambda>0$.

For $p\le n-2$, equality in the product bound for $AU_\Gamma$
requires $A=V_*f(\rho)$ by~\eqref{averages}. For $p=n-1$, substituting
\eqref{stationary-I} and~\eqref{degree} into $cN^2=AI$ gives the
same value of $A$.

\noindent\emph{The spectrum.}
With $d\mu=W_*^n/V_*$, equality holds throughout
\begin{equation}\label{jensen-equality}
 \frac{A}{V_*}=\int_X z^\gamma\,d\mu
 \le\int_X f(\psi_*)\,d\mu
 \le f\left(\int_X\psi_*\,d\mu\right)\le f(\rho).
\end{equation}

Strict concavity in~\eqref{jensen-equality} makes $\psi_*$ constant.
Strict decrease of $f$ and $P\le \psi_*$ then give
\[
 P=\psi_*=\rho,\qquad f(\psi_*)=z^\gamma=S^\gamma f(\psi_*).
\]
Thus $S=1$. The weakly positive form $\Psi-\chi^p$ has zero
trace relative to $W_*$ and hence vanishes.

Equality in $P\le r_1y^{n-1}\le S^k\psi_*$ in Lemma~\ref{pointwise}
gives $r_2=\cdots=r_n$. Indeed, apply the equality case
of~\eqref{mac} to the product for $p<n-1$ and to $e_{p-1}$ for
$p=n-1>1$. For $n=2$ there is only one remaining eigenvalue.
Now $S=1$ and $\psi_*=\psi(s)$ give
\begin{equation}\label{spec}
 (r_1,\ldots,r_n)=q_s^{-1/p}(s,1,\ldots,1).
\end{equation}

\noindent\emph{The Lee form.}
Set $\omega_0=q_s^{-1/p}W_*$ and $\alpha=\theta-d\log F_*$.
Equality in~\eqref{density} makes $\alpha$ a minimizer for $N$.
Since $z$ is constant, equality in Cauchy--Schwarz makes $\E$
constant. By~\eqref{density}, $\sqrt c\,P|\alpha^{1,0}|_\chi
=(z^\gamma\E)^{1/2}$, so $|\alpha^{1,0}|_\chi$ is constant and nonzero.

If $\alpha_i\ne0$, equality in~\eqref{cofactor} requires $z_i=z_1$.
For $s<1$ only $i=1$ is possible by~\eqref{spec}, giving
$\chi=\tau+s\beta$. For $s=1$, $\chi=\omega_0$.
In either case $c_\alpha =s|\alpha^{1,0}|_\chi^2$ is constant and
$J\alpha\wedge\chi^{n-1}=J\alpha\wedge\omega_0^{n-1}$.
By~\eqref{norm-min} and~\eqref{gauduchon}, $\alpha$ is co-closed
for $\omega_0$. Since $\chi^n=s\omega_0^n$ and
$N=\sqrt{c_\alpha /s}\,V_\chi$, \eqref{ratio} gives~\eqref{Nvolume}.
For $p\le n-2$, substitution in~\eqref{bound} gives
$\lambda=ps\,c_\alpha$, as claimed.
\end{proof}

\subsection*{An identity in all degrees}
Let $\omega_0$ be LCK with co-closed Lee form $\alpha$ of constant
nonzero length. Use~\eqref{split} and take norms with respect to
$\omega_0$. Set
\begin{equation}\label{T-def}
 T=\frac{\Theta_\alpha}{2c_\alpha}=-\frac{d(J\alpha)}{2c_\alpha},
 \qquad t=\langle T,\beta\rangle_{\omega_0}.
\end{equation}
Expanding $d(J\alpha\wedge\omega_0^r)$ by~\eqref{lck} and~\eqref{split}
shows that co-closedness of $\alpha$ is equivalent to the first identity
below. The second follows locally by differentiating
$\omega_0^j=e^{jf}(e^{-f}\omega_0)^j$ with $\alpha=df$.
\begin{equation}\label{traceT}
 \tr_{\omega_0}T=r,\qquad
 \sqrt{-1}\partial\bar\partial(\omega_0^j)=j\,c_\alpha (j\beta-T)\omega_0^j .
\end{equation}

\begin{lemma}\label{square}
For $\chi=\tau+s\beta$, $0<s\le1$, we have
\begin{equation}\label{remainder}
 J_p:=\int_X \bigl(T-(m-1)\beta\bigr)\chi^p\omega_0^{m-1}
 =\frac{ps}n V_{\omega_0}+\frac{p(1-s)}{n^2r}
 \int_X|T-\tau|^2\omega_0^n .
\end{equation}
\end{lemma}
\begin{proof}
Apply the second identity of~\eqref{curv-stokes} to $\omega_0$.
Dividing by $c_\alpha^2$ and using~\eqref{traceT} gives
\[
 \int_X(r^2-|T|^2)\omega_0^n=(n-2)\int_X(r-t)\omega_0^n .
\]
Since $|T-\tau|^2=|T|^2-r+2t$, we obtain
\begin{equation}\label{square-id}
 \int_X|T-\tau|^2\omega_0^n=n\int_X t\,\omega_0^n .
\end{equation}
Expanding $\chi^p=\omega_0^p-p(1-s)\beta\omega_0^{p-1}$ gives
\[
 \frac{(T-(m-1)\beta)\chi^p\omega_0^{m-1}}{\omega_0^n}
 =\frac pn-\frac{p(1-s)(r-t)}{nr}
 =\frac{ps}n+\frac{p(1-s)t}{nr}.
\]
Integration and~\eqref{square-id} give~\eqref{remainder}.
\end{proof}

\subsection*{Equality in the lower degrees}
When $\rho=1$, the square in Lemma~\ref{square} has zero coefficient.
The rank restriction on $\xi$ then determines the equality case.

\begin{lemma}\label{boundary}
For $1\le p\le n-2$, equality in~\eqref{direction} forces $T=\tau$.
For~\eqref{bound} the only additional possibility is
$\rho=1$, $p=n-2$ and $T=r\beta$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{stationary} for~\eqref{bound}. The case of
\eqref{direction} corresponds to $\Gamma=\xi^{p+1}$ and
$\varepsilon=0$.

\noindent\emph{Case $\rho<1$.}
Integration by parts in~\eqref{traceT} gives
\begin{equation}\label{lower-J}
 J_p=-\frac{\int_X \sqrt{-1}\partial\bar\partial(\chi^p)\omega_0^{m-1}}{(m-1)c_\alpha}
     =\frac{ps}{m-1}\int_X\Gamma\omega_0^{m-1}
     \le\frac{ps}n V_{\omega_0} .
\end{equation}
Indeed $-\sqrt{-1}\partial\bar\partial(\chi^p)=ps\,c_\alpha \Gamma$, and each $\xi$ in~\eqref{hull}
has rank at most $n-1$ and satisfies $\xi\le\chi\le\omega_0$.
Thus $\xi^{p+1}\omega_0^{m-1}\le(m-1)\omega_0^n/n$.
Since $s<1$, \eqref{lower-J} and~\eqref{remainder} give $T=\tau$.

\noindent\emph{Case $\rho=1$.}
Now $s=1$ and $\chi=\omega_0$ by~\eqref{model}. From
$-\sqrt{-1}\partial\bar\partial(\chi^p)=p\,c_\alpha \Gamma$ and~\eqref{traceT} we get
\begin{equation}\label{proj}
 \Gamma=(T-p\beta)\chi^p,\qquad
 \Gamma\chi^{m-1}=\frac{m-1}n\chi^n
 \quad\text{almost everywhere}.
\end{equation}
Each $\xi$ in~\eqref{hull} has at most $n-1$ nonzero eigenvalues,
all at most one. Thus $\xi^{p+1}\chi^{m-1}/\chi^n\le(m-1)/n$,
with equality only for $\xi=\chi-\pi$ with $\pi$ a rank-one
orthogonal projection. By~\eqref{proj} every summand of positive
weight attains this maximum.

Let $R$ be the corresponding average of the projections $\pi$.
Since $\pi\wedge\pi=0$, we have
$\Gamma=(\chi-(p+1)R)\chi^p$. Wedging with $\chi^p$ is injective
on two-forms by linear Lefschetz theory. Therefore
\begin{equation}\label{block}
 K:=\chi-T,\qquad K+p\beta=(p+1)R\ge0,\qquad \tr_\chi K=1 .
\end{equation}
The inequality extends everywhere by continuity.

Write $K_0$ for the restriction of $K$ to $\ker\alpha^{1,0}$ and $a_j=e_j(K_0)/\binom rj$.
By~\eqref{block}, $K_0\ge0$ and $\tr K_0\le p+1\le r$. Thus
$1\ge a_1\ge\cdots\ge a_r\ge0$ by Maclaurin's inequalities.

Set $\Xi=\sum_{j=0}^r K^j\chi^{r-j}$.
Since $T=\chi-K$ and $dK=d\chi=\alpha\wedge\chi$,
\[
 T\Xi=\chi^n-K^n,\qquad
 d\Xi=n\alpha\wedge\sum_{j=0}^{r-1}K^j\chi^{r-j}.
\]
Integrating $d(J\alpha\wedge\Xi)$ and using
$n\beta K^j\chi^{r-j}=a_j\chi^n$ yields
$\int_X K^n=-\int_X\sum_{j=1}^{r-1}a_j\chi^n$. Consequently
\begin{equation}\label{det-id}
 0\le\int_X(K+p\beta)^n
 =\int_X\left(pa_r-\sum_{j=1}^{r-1}a_j\right)\chi^n\le0 .
\end{equation}
Equality in~\eqref{det-id} gives $a_1=a_r\le a_1^r$.
Thus $a_1=0$ or $1$. The trace and determinant then give
$K_0=0$ or $K_0=\Id$, respectively. Connectedness makes the choice global.

If $K_0=0$, positivity in~\eqref{block} forces the mixed block to
vanish, so $K=\beta$ and $T=\tau$. If $K_0=\Id$, then $p=r-1$
and the normal entry of $K+p\beta$ vanishes. Again the mixed block
is zero, giving $T=r\beta$ and $R=\tau/r$. This last matrix has
rank $r\ge2$. For~\eqref{direction}, $R$ is a single rank-one
projection, so only $T=\tau$ remains.
\end{proof}

\begin{remark}
The alternative $T=r\beta$ is the curvature condition for
equality in~\eqref{scalar-high}. Locally it is equivalent to $\partial\bar\partial(e^{rf})=0$
for $\alpha=df$. If such an $\omega_0$ exists with co-closed Lee
form of constant nonzero length, take $p=n-2$, $\omega=\chi=\omega_0$
and $\Psi=\chi^p$. Then~\eqref{traceT} gives equality in~\eqref{bound}
with $\varepsilon=0$, $\lambda=p\,c_\alpha$ and $\Gamma=\beta\chi^{n-2}$,
the average of $(\chi-\pi)^{n-1}$ over the $r$ coordinate projections
in $\ker\alpha^{1,0}$. We do not know whether such compact examples exist for $n\ge3$.
\end{remark}

\subsection*{The weight degree at equal volumes}
Under the hypotheses of Theorem~\ref{quant}\textup{(ii)},
\eqref{volume-equality} gives $\Psi=\chi^{n-1}$ and $\chi$ conformal
to $\omega$ when $\rho=1$. Thus $\chi$ is Gauduchon and its Lee
form $\alpha$ is co-closed by~\eqref{gauduchon}. Equality in~\eqref{degree} is equivalent
to $\alpha$ having constant length. Necessity follows from
Lemma~\ref{stationary}. Conversely, for $\omega_0=\chi$,
\eqref{norm-min} and~\eqref{traceT} give
\[
 N^2=c_\alpha V_\chi^2,\qquad
 \deg_{\Psi}(L_\theta)=\frac{2(n-1)}n c_\alpha V_\chi .
\]
Since $\Lambda=V_\chi$, equality follows. Parallelism can fail.

\begin{example}[Oeljeklaus--Toma manifolds]\label{ot}
Use the compact quotient of $\mathbb H^r\times\mathbb C$
associated to a number field with $r$ real embeddings and one
complex pair~\cite{OT}. Such fields exist for every $r$.
Indeed, start with a monic real polynomial of degree $r+2$ with
$r$ distinct real roots and a nonreal conjugate pair. Approximate
the lower coefficients by rationals with a common odd denominator
and even numerators, taking the constant numerator to be $2$
modulo $4$. The signature persists under a sufficiently small
perturbation. Clearing denominators gives irreducibility by
Eisenstein's criterion at $2$.

On the cover write $y_j=\operatorname{Im}z_j$,
$f=\sum_{j=1}^r\log y_j$ and $\alpha=df$. With $\sigma$
from~\eqref{lee-square}, set
\begin{equation}\label{ot-metric}
 A=-\sqrt{-1}\partial\bar\partial f
  =\sum_{j=1}^r\frac{\sqrt{-1}\,dz_j\wedge d\bar z_j}{4y_j^2},
 \qquad
 \chi=\omega=A+\sigma+\sqrt{-1}\,e^f dw\wedge d\bar w .
\end{equation}
Translations by the ring of integers preserve the forms
in~\eqref{ot-metric}. A totally positive unit acts by
$(z_j,w)\mapsto(a_jz_j,bw)$ with $|b|^2\prod_j a_j=1$, so $\chi$
descends. By Dirichlet's unit theorem the vectors $(\log a_j)_j$
span $\mathbb R^r$. Thus some period $\sum_j\log a_j$ is nonzero.
The metric is strict LCK since
\[
 e^{-f}\chi=\sqrt{-1}\partial\bar\partial(e^{-f})
             +\sqrt{-1}\,dw\wedge d\bar w .
\]

For $r=1$ this is a normalization of Tricerri's
metric~\cite{Tricerri} on an Inoue surface of type $S^0$~\cite{Inoue}.

\noindent\emph{Degree equality.}
On the first $r$ directions the sole nonzero eigenvalue of
$\sigma$ relative to $A$ is $r$. Hence
\[
 c_\alpha=\frac{r}{r+1},\qquad
 \tr_\chi A=r-1+\frac1{r+1}=r c_\alpha .
\]
Since $\Theta_\alpha=2A$, the trace identity gives
$d(J\alpha\wedge\chi^r)=0$. The Lee form therefore has constant
length and is co-closed, giving equality in~\eqref{degree} for
$\Psi=\chi^{n-1}$. Yet $A$ is positive on the Lee line.
By~\eqref{vaisman-test} and Gauduchon uniqueness~\cite{Gau},
this conformal class contains no Vaisman metric.

\noindent\emph{Scalar error.}
For $n\ge3$ the rank of $A$ is $r>1$, so the curvature condition
$A=r\sigma$ for equality in~\eqref{scalar-high} fails.
Take $p=n-2$ and $\Psi=\chi^p$. The eigenvalues
of $H_p=A-p\sigma$ relative to $\chi$ are $1$ with multiplicity
$r-1$, $0$ on the $w$-line, and $(1-pr)/(r+1)<0$ on the Lee line.
By~\eqref{scalar-tensor} the least $L$ is the mean of the largest
$r$ eigenvalues, namely $(r-1)/r$. Since $N^2=c_\alpha V_\chi^2$,
\begin{equation}\label{ot-scalar}
 C_{n,n-2}(1)\le\frac{L}{c_\alpha}=1-\frac1{(n-1)^2}.
\end{equation}
In particular, \eqref{scalar-range} and~\eqref{ot-scalar} give
$1/3\le C_{3,1}(1)\le3/4$. Restricting the infimum to Gauduchon
metrics raises the lower bound to $1/2$ by~\eqref{scalar-high}.
\end{example}

\begin{proof}[Proof of Theorem~\ref{rigid}]
\emph{Necessity.}
Assume equality at the prescribed ratio and take $\omega_0$
from Lemma~\ref{stationary}. By~\eqref{vaisman-test}, it suffices
to show $T=\tau$. For $p\le n-2$, this is precisely
Lemma~\ref{boundary} applied to~\eqref{direction}.

Let $p=n-1$. Since $\partial\bar\partial\Psi=0$, we may replace $\theta$ by
$\alpha$ in~\eqref{deg-def}. Thus~\eqref{T-def}, equality
in~\eqref{degree} and~\eqref{Nvolume} give
\[
 J_{n-1}=\frac{\deg_{\chi^{n-1}}(L_\theta)}{2c_\alpha}
        =\frac{n-1}{nc_\alpha}\frac{N^2}{\Lambda}
        =\frac{(n-1)s}{n}V_{\omega_0} .
\]
Here $\rho<1$ by hypothesis, so $s<1$. The square
in~\eqref{remainder} therefore integrates to zero.
Thus $T=\tau$ and $\omega_0$ is Vaisman.

\noindent\emph{Sufficiency.}
Let $\omega_0$ be a Vaisman metric conformal to $\omega$.
Choose $s$ by~\eqref{ratio} and take $\chi=\tau+s\beta$ and
$\Psi=\chi^p$. Since $T=\tau$ is closed, \eqref{traceT} gives
\begin{equation}\label{vaisman-eq}
 \sqrt{-1}\partial\bar\partial(\chi^p)=-ps\,c_\alpha \tau^{p+1},\qquad
 \deg_{\chi^{n-1}}(L_\theta)=\frac{2(n-1)}n c_\alpha sV_{\omega_0} .
\end{equation}
The Lee form $\alpha$ has constant $\chi$-length and
$d(J\alpha\wedge\chi^{n-1})=0$. By~\eqref{norm-min} and~\eqref{mass},
\[
 N^2=c_\alpha sV_{\omega_0}^2,\qquad V_\chi=sV_{\omega_0},\qquad V_*=q_s^kV_{\omega_0},\qquad \Lambda=V_{\omega_0} .
\]
For $p\le n-2$ take $\xi=\tau$ and $\lambda=ps\,c_\alpha$.
Then $\xi\le\chi$, $\xi^n=0$ and~\eqref{vaisman-eq} gives
$\sqrt{-1}\partial\bar\partial\Psi=-\lambda\xi^{p+1}$ with $pN^2=\lambda\Lambda^2$. For $p=n-1$,
$\tau^n=0$ gives $\partial\bar\partial\Psi=0$ and
$\deg_{\Psi}(L_\theta)\Lambda=2(n-1)N^2/n$. Thus the required equality is
attained at the prescribed ratio.
\end{proof}

\section*{Funding}
Kefeng Liu is partially supported by the National Key Research and
Development Program of China (grant~2024YFA1013201), the Natural Science
Foundation of Chongqing (grant~CSTB2024NSCQ-LZX0040), and the Special
Project of Chongqing Municipal Science and Technology Bureau
(grant~2025CCZ015).

Liangdi Zhang is supported by the National Natural Science Foundation
of China (grant~12601080), the General Program of the Natural Science
Foundation of Chongqing (grant~CSTB2026NSCQ-GPX1340), the Scientific
Research Foundation of Chongqing University of Technology
(grant~2026ZDZ012), the Youth Project of the Science and Technology
Research Program of Chongqing Education Commission of China
(grant~KJQN202601108), and the Chongqing Natural Science Foundation
Innovation and Development Joint Fund (grant~CSTB2025NSCQ-LZX0059).

\section*{Declaration of AI use}
The authors used ChatGPT for preliminary proof development, numerical
experiments, and proofreading, and OpenAI Codex to revise the exposition,
cross-references, and typesetting. The authors take full responsibility
for the content of this article.

\setlength{\parskip}{0pt}
\setlength{\bigskipamount}{7pt plus 1pt minus 1pt}

\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{1.5pt plus .4pt minus .25pt}

\bibitem{AI}
B. Alexandrov and S. Ivanov,
\href{https://arxiv.org/abs/math/9901090}{\emph{Vanishing theorems on
Hermitian manifolds}}, Differential Geom. Appl. \textbf{14} (2001), 251--265.

\bibitem{Al}
L. Alessandrini, \emph{Forms and currents defining generalized
$p$-K\"ahler structures}, \arxiv{1707.03187v1} (2017).

\bibitem{AA}
L. Alessandrini and M. Andreatta, \emph{Closed transverse $(p,p)$-forms
on compact complex manifolds}, Compositio Math. \textbf{61} (1987),
181--200. Erratum, ibid. \textbf{63} (1987), 143.

\bibitem{AGL}
D. Angella, V. Guedj, and C. H. Lu,
\doi{10.1090/tran/8916}{\emph{Plurisigned Hermitian metrics}},
Trans. Amer. Math. Soc. \textbf{376} (2023), 4631--4659.
Numbering follows \arxiv{2207.04705v1}.

\bibitem{AO}
D. Angella and A. Otiman, \emph{A note on compatibility of special
Hermitian structures}, to appear in J. Symplectic Geom.,
\arxiv{2306.02981v2}.

\bibitem{CZvolume}
S. Chen and F. Zheng, \emph{Fino--Vezzoni conjecture in arbitrary
dimension}, \arxiv{2612.25977} (2026).

\bibitem{CZcriterion}
S. Chen and F. Zheng, \emph{The verification of the Streets--Tian
conjecture}, \arxiv{2612.28035} (2026).

\bibitem{CR}
I. Chiose and R. R\u{a}sdeaconu, \emph{Remarks on astheno-K\"ahler
manifolds, Bott--Chern and Aeppli cohomology groups}, Ann. Global
Anal. Geom. \textbf{63} (2023), Paper No.~24. \arxiv{2210.14126}.

\bibitem{FL}
H. Fang and M. Lai, \emph{On the geometric flows solving K\"ahlerian
inverse $\sigma_k$ equations}, Pacific J. Math. \textbf{258} (2012),
291--304.

\bibitem{FGV}
A. Fino, G. Grantcharov, and M. Verbitsky,
\doi{10.1007/s00208-025-03122-9}{\emph{Special Hermitian structures on
suspensions}}, Math. Ann. \textbf{392} (2025), 1099--1118.
Conjecture numbering follows \arxiv{2208.12168v3}.

\bibitem{FGVe}
A. Fino, G. Grantcharov, and L. Vezzoni,
\emph{Astheno-K\"ahler and balanced structures on fibrations},
Int. Math. Res. Not. IMRN (2019), no.~22, 7093--7117. \arxiv{1608.06743}.

\bibitem{FV}
A. Fino and L. Vezzoni,
\doi{10.1016/j.geomphys.2014.12.010}{\emph{Special Hermitian metrics on
compact solvmanifolds}}, J. Geom. Phys. \textbf{91} (2015), 40--53. \arxiv{1502.03476}.

\bibitem{Gau}
P. Gauduchon, \emph{Le th\'eor\`eme de l'excentricit\'e nulle},
C. R. Acad. Sci. Paris S\'er. A-B \textbf{285} (1977), A387--A390.

\bibitem{GO}
G. Gentili and A. Otiman, \emph{On the existence of special Hermitian
metrics on lcK manifolds}, \arxiv{2612.03955} (2026).

\bibitem{Inoue}
M. Inoue, \emph{On surfaces of class $\mathrm{VII}_0$},
Invent. Math. \textbf{24} (1974), 269--310.

\bibitem{Istrati}
N. Istrati, \doi{10.4171/JEMS/1633}{\emph{Vaisman manifolds with
vanishing first Chern class}}, J. Eur. Math. Soc. (2025).
Numbering follows \arxiv{2304.02582v1}.

\bibitem{KS}
N. V. Krylov and M. V. Safonov,
\doi{10.1070/IM1981v016n01ABEH001283}{\emph{A certain property of
solutions of parabolic equations with measurable coefficients}},
Math. USSR-Izv. \textbf{16} (1981), 151--164.

\bibitem{LU}
A. Latorre and L. Ugarte, \doi{10.1016/j.crma.2016.11.004}{\emph{On
non-K\"ahler compact complex manifolds with balanced and astheno-K\"ahler
metrics}}, C. R. Math. Acad. Sci. Paris \textbf{355} (2017), 90--93.

\bibitem{MM}
A. Moroianu and S. Moroianu, \emph{On pluricanonical locally
conformally K\"ahler manifolds}, Int. Math. Res. Not. IMRN (2017),
no.~14, 4398--4405.

\bibitem{OT}
K. Oeljeklaus and M. Toma, \emph{Non-K\"ahler compact complex manifolds
associated to number fields}, Ann. Inst. Fourier (Grenoble)
\textbf{55} (2005), 161--171.

\bibitem{OOS}
L. Ornea, A. Otiman, and M. Stanciu, \emph{Compatibility between
non-K\"ahler structures on complex (nil)manifolds}, Transform. Groups
\textbf{28} (2023), 1669--1686.

\bibitem{OVbook}
L. Ornea and M. Verbitsky, \emph{Principles of Locally Conformally
K\"ahler Geometry}, Progress in Mathematics, vol.~354,
Birkh\"auser, Cham, 2024. \arxiv{2208.07188v6}.

\bibitem{OV}
L. Ornea and M. Verbitsky,
\doi{10.1093/imrn/rnaf014}{\emph{Balanced metrics and Gauduchon cone of
locally conformally K\"ahler manifolds}}, Int. Math. Res. Not. IMRN
(2025), no.~3, rnaf014. Numbering follows \arxiv{2407.04623v2}.

\bibitem{PSY}
C. Pan, L. Sheng, and H. You, \emph{Weight-degree positivity for strict
locally conformally K\"ahler manifolds}, \arxiv{2612.01497} (2026).

\bibitem{Par}
F. Paradiso, \emph{Locally conformally balanced metrics on almost
abelian Lie algebras}, Complex Manifolds \textbf{8} (2021), 196--207.

\bibitem{PT}
D. H. Phong and D. T. T\^o,
\doi{10.24033/asens.247}{\emph{Fully non-linear parabolic equations on
compact Hermitian manifolds}}, Ann. Sci. \'Ec. Norm. Sup\'er. (4)
\textbf{54} (2021), 793--829. Numbering follows \arxiv{1711.10697v2}.

\bibitem{SW}
J. Song and B. Weinkove, \emph{On the convergence and singularities of
the $J$-flow with applications to the Mabuchi energy}, Comm. Pure Appl.
Math. \textbf{61} (2008), 210--229.

\bibitem{TWWY}
V. Tosatti, Y. Wang, B. Weinkove, and X. Yang,
\doi{10.1007/s00526-014-0791-0}{\emph{$C^{2,\alpha}$ estimates for nonlinear
elliptic equations in complex and almost complex geometry}},
Calc. Var. Partial Differential Equations \textbf{54} (2015), 431--453.

\bibitem{Tricerri}
F. Tricerri, \emph{Some examples of locally conformal K\"ahler
manifolds}, Rend. Sem. Mat. Univ. Politec. Torino \textbf{40}
(1982), no.~1, 81--92.

\bibitem{Vaisman}
I. Vaisman,
\doi{10.1090/S0002-9947-1980-0586733-7}{\emph{On locally and globally
conformal K\"ahler manifolds}}, Trans. Amer. Math. Soc. \textbf{262}
(1980), 533--542.

\bibitem{V82}
I. Vaisman, \emph{Generalized Hopf manifolds}, Geom. Dedicata
\textbf{13} (1982), 231--255.
\end{thebibliography}
\end{document}